\documentclass[11pt]{article}
\usepackage[letterpaper,textwidth=6.18in,textheight=9in,centering]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{enumitem}
\usepackage[hidelinks,bookmarksnumbered]{hyperref}
\hypersetup{pdftitle={Algebraic integrability and compact caustics of higher-dimensional billiards},pdfauthor={Peiwei Wu and Qian Peng}}
\setlist{leftmargin=*,itemsep=3pt,topsep=5pt}
\newtheorem{mainthm}{Theorem}

\newtheorem{lemma}{Lemma}[section]
\newtheorem{proposition}[lemma]{Proposition}
\newtheorem{corollary}[lemma]{Corollary}
\theoremstyle{remark}
\newtheorem{remark}[lemma]{Remark}
\numberwithin{equation}{section}
\newcommand{\R}{\mathbb R}
\newcommand{\C}{\mathbb C}
\newcommand{\B}{\overline{\mathbb B}}
\newcommand{\LL}{\mathcal L}
\newcommand{\FF}{\mathcal F}
\newcommand{\EE}{\mathcal E}
\newcommand{\dd}{\mathrm d}
\newcommand{\tr}{\operatorname{tr}}
\newcommand{\rank}{\operatorname{rank}}
\newcommand{\SO}{\mathrm{SO}}
\newcommand{\ang}[2]{\langle #1,#2\rangle}
\newcommand{\norm}[1]{\lVert #1\rVert}
\newcommand{\sref}[1]{Section~\ref{#1}}
\newcommand{\tref}[1]{Theorem~\ref{#1}}
\newcommand{\lref}[1]{Lemma~\ref{#1}}
\allowdisplaybreaks[2]
\title{Algebraic integrability and compact caustics of higher-dimensional billiards}
\author{Peiwei Wu \and Qian Peng\thanks{Corresponding author. \href{mailto:qianpeng@student.unimelb.edu.au}{qianpeng@student.unimelb.edu.au}.}}
\date{December 18, 2026; expanded December 25, 2026}

\begin{document}
\maketitle

\begin{abstract}
A bounded connected Euclidean billiard of dimension $d\ge3$ with
$C^2$ boundary admits $d-1$ independent commuting algebraic first
integrals at unit speed if and only if it is a solid ellipsoid or a
confocal shell. More generally, on every other table, $k$ independent
global algebraic integrals with Poisson matrix of rank $2s$ satisfy
$k-s\le d-2$. For finite tuples on lines, reflection must preserve
the set of joint values or a coherent choice on whole oriented lines.
At a cubic contact in a complex tangent direction, the limiting
reflection law has Zariski dense orbits in one symplectic plane.
Every maximal commuting rank from zero to $d-2$ occurs
on a real analytic, positively curved nonellipsoid.

Among convex $C^2$ tables compactly contained in hyperbolic
space or an open hemisphere, completeness characterizes quadrics. We extend Gruber's convex caustic theorem to both settings
without boundary regularity. In all three geometries, if reflection
in a convex table preserves the tangent lines of a compact immersed
$C^2$ hypersurface in its interior, each component maps
diffeomorphically onto a quadric confocal with the table. No match
of contacts is prescribed.
\end{abstract}

\section{Results and background}\label{sec:intro}

The billiard inside an ellipsoid has a complete system of commuting
first integrals. It also has a family of interior hypersurfaces whose
tangent lines are preserved by reflection. In dimensions at least three
one polynomial integral need imply neither property. We prove rigidity
separately for completeness and for invariant tangencies. The two
arguments meet in the classification of tables with holes, where
completeness forces the inner boundary to be a caustic of the outer
billiard. Once this invariance has been established, confocality follows
from Gruber's convex caustic theorem~\cite{Gruber}. The difficulty is to
derive invariance under a single reflection from common first integrals,
without assuming that the two billiard maps commute.

Throughout, $d\ge3$, $n=d-1$, and smooth means $C^\infty$. A Euclidean
table is a connected bounded open subset $\Omega\subset\R^d$ with
$C^2$ embedded boundary unless stated otherwise. We use the symplectic space of oriented lines
\[
 \LL=\{(x,v):v^2=1\}/((x,v)\sim(x+sv,v)),\qquad
 \omega=\dd(v\cdot\dd x).
\]
Here and below squares of vectors denote scalar squares, extended
\emph{bilinearly} over $\C$. Changing the representative adds $\dd s$
to the primitive. The restricted two-form has precisely the flight
direction as kernel, so $\LL$ is symplectic of dimension $2n$. A
transverse reflection at $x$ sends $v$ to
$v-2(v\cdot N)N$ for a unit normal $N$. At a varying hit it preserves
$v\cdot\dd x$, hence induces a local symplectic map. Brackets of free
integrals can equally be taken before reduction because their Hamiltonian
fields preserve speed and project modulo flight.

\subsection{Integrals and rank}
An integral is conserved on free segments and across every transverse
collision where defined. At a collision one compares the two adjacent
flight germs, not arbitrary assigned values on the boundary. We use
the following classes.
\begin{enumerate}[label=(\roman*)]
\item Polynomials in velocity with smooth position coefficients, restricted
to unit speed, or rational functions on $\LL$, allowing poles and
requiring identities on the regular locus.
\item Smooth functions on the interior unit phase space algebraic in
velocity at each fixed position. Algebraicity is over the function
field of the velocity sphere. The coefficients need not vary analytically
with position. No uniform degree is required in this definition.
\item Finite algebraic tuples on $\LL$. Over its complex rational
function field take finitely many finite extensions generated by tuples
and include all conjugate joint values. A sheet evaluates all entries
by the \emph{same} field embedding. The set of joint values is preserved
on generic transverse reflection pencils.
\end{enumerate}
Here generic identities hold on a dense subset of the full regular
incidence, with both mark and direction varying. Ordinary lines are
those on the open locus of finite, unramified joint values without
poles. For a single irreducible tuple we also allow one coherent choice. We
assign a joint value to every ordinary whole oriented line, the same on
all its segments, and require conservation at every transverse collision
where both determinations are ordinary.

Rank is generic differential rank on the unit reduction. For algebraic
tuples we take rank over $\C$ in the complexified cotangent space and
test independence and Poisson rank on each irreducible joint component.
For a preserved union the list must be independent on each component.
We use $2s$ for the maximum of their generic bracket ranks, so that
the bound on bracket rank holds on every sheet. Real and imaginary parts
of one branch do not automatically count as two commuting integrals.
As separate entries they must pass the joint conservation, independence
and bracket tests. Completeness means rank $n$ with pairwise zero
brackets on every component. Energy is not counted.

There is a useful larger class at the same numerical threshold.
For a branch $F$ let $W$ be the span of its Hamiltonian vectors.
If the bracket rank on this branch is $2s'$, then
\[
 \dim(W\cap W^\omega)=k-2s'\le \dim W^\omega=2n-k .
\]
Thus $k-s'\le n$, with equality precisely when
$\ker\dd F=W^\omega$ is isotropic. If $k-s=n$ for the maximum
bracket rank, equality holds on \emph{every} branch. We call this
the isotropic-kernel condition. It allows noncommuting integrals.

These are global definitions. For the rank obstruction on a convex
table alone, it suffices that for each finite length the two endpoint
fibers share a joint value on a dense subset of the regular chains.
The sheet may depend on the chain. Matching the entries separately
could use incompatible embeddings. This weaker endpoint test does not
replace global conservation in the classification of tables with holes.
For $A=A^T>0$ put
\[
 \EE(A)=\{x:x^TA^{-1}x<1\}.
\]
We allow common translations of all bodies in formulas using this
notation. Confocality for nested ellipsoids means that their shape
matrices differ by a scalar matrix in these same centered coordinates.

\begin{mainthm}[Complete systems]\label{thm:main}
For connected boundary, completeness in any of the above classes is
equivalent to $\Omega=\EE(A)$. If a boundary component is not an
ellipsoid, any independent list of $k$ integrals with generic Poisson
matrix of rank $2s$ satisfies
\begin{equation}\label{eq:rank}
                         k-s\le d-2.
\end{equation}
In particular the commuting rank is at most $d-2$. A polynomial
integral constant on all tangent lines of that component is constant.
\end{mainthm}

\begin{mainthm}[Several boundary components]\label{thm:shell}
Without the connected-boundary hypothesis the only additional complete
tables for the global integrals above are
\[
 \EE(A)\setminus\overline{\EE(A-\lambda I)},\qquad
 0<\lambda<\lambda_{\min}(A).
\]
The classification is unchanged if completeness is replaced by the
existence of an independent global tuple with $k-s=d-1$. In particular
\eqref{eq:rank} holds even for a table all of whose components are
ellipsoids unless the table is a solid ellipsoid or a confocal shell.
Both confocal shells and solid ellipsoids have complete polynomial
systems of velocity degree at most two, including with repeated axes.
\end{mainthm}

Neither theorem requires convexity, positive curvature, a degree bound
on the given integrals, or a hypothesis on the complex projective
closure of a mirror. The mirror need not be algebraic. The difference
of one in \eqref{eq:rank} cannot be improved even for algebraic mirrors.

\begin{mainthm}[Partial integrability]\label{thm:partial}
Every integer from $0$ through $d-2$ is the exact maximal commuting
rank of a real analytic, positively curved nonellipsoid, simultaneously in the
polynomial, rational and algebraic classes. At the upper endpoint one
may take
\begin{equation}\label{eq:quartic}
                 (|x|^2+1)^2+x_d^2<2.
\end{equation}
Its irreducible boundary has projective closure singular along the entire
isotropic quadric at infinity. Its polynomial integrals on the unit
reduction are exactly the polynomials in
$L_{ij}=x_i v_j-x_jv_i$, $1\le i<j\le d-1$. Rational integrals are
rational in these momenta, and algebraic integrals are algebraic over
their field.

More generally, the polynomial and rational conclusions hold for
every convex $C^2$ nonellipsoid invariant under horizontal
$\SO(d-1)$. So does the algebraic conclusion for setwise preserved
finite tuples. For a single coherent determination or a smooth
velocity-algebraic integral the latter conclusion holds if, at some
equator of maximal radius $R$, the meridian curvature $\gamma$
satisfies $R\gamma\ne1$.
\end{mainthm}

\subsection{Two meanings of caustic}
Let $K$ be a nonempty compact convex set strictly inside a convex table.
The \emph{support condition} at a boundary mark is that every line
through the mark meeting $K$ but missing its ambient interior reflects
to a line meeting $K$. At a nonsmooth mark one supporting normal is to
work for the entire pencil. In lower dimension the test includes every
line meeting $K$. For an immersed hypersurface, instead, a tangent line
passes through an image point in a tangent direction of some sheet.
Invariance means that reflection at either boundary hit gives another
such line, with no prescribed outgoing sheet or contact.
For a general convex table we test at each hit with a unique supporting
normal, whether or not the other hit is regular.

\begin{mainthm}[Compact interior caustics]\label{thm:caustic}
Let $\Omega$ be a bounded convex domain in $\R^d$.

\textup{(Gruber's theorem~\cite{Gruber}, equivalent dense-mark
formulation.)}
The support condition on a dense set of boundary marks holds
if and only if, up to translation,
\begin{equation}\label{eq:focal}
 K=D^{1/2}\B,\qquad \Omega=\EE(D+\mu I),\qquad D=D^T\ge0,\quad \mu>0,
\end{equation}
where $\B$ is the closed unit ball.

\textup{(Invariant tangencies.)} Let a
nonempty compact $(d-1)$-manifold without boundary be mapped into
$\Omega$ with invariant tangent lines. For a $C^1$ embedding the table
is an ellipsoid and each component maps onto a confocal ellipsoid
boundary. This is a corollary of the support assertion. The same
conclusion holds for a $C^2$ immersion, component by component on the
compact source, with no convexity or injectivity assumption on its sheets.
Each component maps diffeomorphically onto its image, although
different components may have the same image.
\end{mainthm}

\begin{mainthm}[Space forms]\label{thm:curved}
Let the table be convex, with compact closure in hyperbolic space or
with its entire closure contained in an open hemisphere of the sphere.
A $C^2$ mirror is a projective quadric if and only if it admits a
complete system of algebraic integrals. This equivalence holds for
polynomial, rational or finite algebraic functions of the unit
geodesic bivector (with the joint-value conventions above), and
also for smooth first integrals algebraic in velocity on each
interior unit fiber. For a $C^2$ nonquadric mirror the bound
\eqref{eq:rank} holds.

Under the same chart hypotheses both caustic assertions of
\tref{thm:caustic} hold for arbitrary convex bodies as tables, with
the same source regularity. Supports, including those of
lower-dimensional sets, are taken in the chart. Reflection and
confocality refer to the space-form metric. The projective pencil
is given by \eqref{eq:dual} and \eqref{eq:ambientpencil} in
\sref{sec:flat}.

Outside these hypotheses, the whole open hemisphere has billiard map
of square equal to the identity on regular states.
\end{mainthm}

\subsection{Relation to earlier work}
For the dynamical study of convex billiards see Birkhoff's 1927
monograph~\cite{Birkhoff} and, for the geometry of lines and confocal
billiards, Tabachnikov~\cite{Tabachnikov}. Several distinct rigidity
questions arise already in the plane. Following the nearly circular
case of Avila, De Simoi and Kaloshin~\cite{ADK}, Kaloshin and Sorrentino
\cite{KS} proved local rigidity near ellipses of arbitrary eccentricity.
Bialy and Mironov~\cite{BM22} proved rigidity for centrally symmetric
convex tables under a foliation hypothesis on the annulus between
grazing and a four-periodic invariant curve. We do not assume such a
foliation or address the general smooth Birkhoff conjecture.

Bolotin~\cite[pp.~33--35]{Bolotin} proved in 1990 that a nonconstant
polynomial integral in the plane puts the boundary on an algebraic curve
and that each \emph{nonsingular irreducible component of the minimal
complex projective closure} has degree one or two. The smoothness here is not just that
of the real oval. In the non-Euclidean criterion of Bolotin
\cite{Bolotin92} one also requires at least one transverse intersection
of the nonlinear component with the absolute, as discussed in
\cite[p.~1009]{Glutsyuk21}. Building on a method of Tabachnikov for outer
billiards~\cite{TabOuter}, Bialy and Mironov~\cite{BM17,BM17curved}
introduced the angular billiard reduction and localized singularities
and inflections of the nonlinear dual components on the dual absolute
(a null conic, a pair of lines in the Euclidean case). Glutsyuk
\cite{Glutsyuk21} solved the resulting algebraic problem, completing
the Bialy--Mironov--Glutsyuk polynomial theorem for two-dimensional
billiards on surfaces of constant curvature, including singular
configurations. The earlier projective hypothesis is not a restriction
on that final surface theorem.

There is a specific obstacle to repeating the planar argument. In the
plane a unit tangent in a chosen orientation is determined by its mark.
Differentiating the integral along that tangent field gives zero because the
position term vanishes by transport and the normal velocity derivative
by reflection, as in \cite{Bolotin}. In higher dimension the tangent
directions at a mark themselves form a sphere. The momenta of
\eqref{eq:quartic} vary on the tangent family. We replace constancy
on this family by a rank test and do not need a projective boundary
equation at all.

There are two distinct higher-dimensional precedents for caustics.
Gruber~\cite[pp.~185--186, 189, 193]{Gruber} classified compact convex
interior caustics of arbitrary Euclidean convex bodies in 1995, including
nonsmooth tables and the limiting focal body for every $d\ge3$. See
also Berger's note added in proof~\cite[p.~110]{Berger}. Neither the
use of a dense set of marks nor the inclusion of flat or point foci
enlarges Gruber's result. We prove the equivalence in \sref{sec:support}.
Our alternative proof develops a local reconstruction from dual sections
that works even when we initially have only a positive-measure set
of definite marks in a space form.

Berger's 1995 local theorem~\cite[pp.~108--110]{Berger} assumes nondegenerate
second forms at the mirror and incoming hypersurface, and a fixed $C^2$
outgoing hypersurface germ for an open family of reflected tangents.
His calculation on p.~110 also discusses nondegenerate outgoing contact,
although the theorem makes no such third assumption.
Glutsyuk~\cite[Theorems~1.7 and~1.10]{Glutsyuk20} extended local rigidity to
space forms for transverse hits with the same distinction between the two contacts.
He also proved confocality for nested strictly convex
billiards with commuting reflection maps, a conjecture of Tabachnikov.
Corollary~\ref{cor:commute} below needs only commutation on a dense
set of lines crossing the inner body and no boundary regularity.
Fierobe~\cite{Fierobe} studied the corresponding local problems for
projective, Riemannian and pseudo-Euclidean reflection laws.
The integrability of the confocal models is classical. See
Veselov~\cite{Veselov88,Veselov} for the Euclidean and non-Euclidean
systems and Dragovi\'c and Radnovi\'c~\cite{DR} for a survey. For
symmetry blocks and their momenta compare Jovanovi\'c and
Jovanovi\'c~\cite[\S\S4--5]{JJ}.

The closest result on integrals is the rational rigidity theorem of
Peng and Wu~\cite{PWrat}. It treats connected $C^2$ mirrors, including
noncompact patches and mirrors of deficient curvature rank, in all
three geometries. Its hypothesis is a complete commuting rational
system on oriented geodesics, or velocity data with one-sided access
on a dense union of patches. It already gives the connected compact
rational case and quartics with $d-2$ commuting polynomial integrals.
We use its idea of joining quadrics by their dual pencils. We give
the argument here because a common joint value need not give a
rational invariant on a general mirror.

Theorems~\ref{thm:main} and~\ref{thm:shell} allow algebraic branching
and detect even systems with isotropic kernel. For several components
the issue is simultaneous invariance. Theorem~\ref{thm:partial}
realizes every intermediate maximum even among analytic mirrors.
In \sref{sec:exp} a single collision suffices because the point
and normal of our examples satisfy no polynomial constraints beyond
those imposed by the rotations. On the geometric side the questions are how
to recover individual sheets from a set of tangent lines, and how
to recover a quadric from a convex mirror when the spherical depth
term in the variation of a sight cone changes sign.

\subsection{Structure of the proof}
On a smooth elliptic patch the proof has three steps.
Sections~\ref{sec:flight}--\ref{sec:contact} pass to line coordinates
and identify a cubic reflection law. Section~\ref{sec:transport}
transports real identities to every branch of that law using Taylor
series at real marks. Section~\ref{sec:rank} tests the leading terms
on all incoming sheets at once. This costs one symplectic pair.
For a $C^2$ mirror we first find smooth patches densely and then rule
out changes of quadric. We give that argument in \sref{sec:regularity}
for all three metrics together.

Section~\ref{sec:systems} constructs the complete systems.
The proof of Gruber's theorem in \sref{sec:support} supplies the
geometric step for shells in \sref{sec:shell} and the reconstruction
used in space forms. Sections~\ref{sec:partial} and~\ref{sec:curved}
treat partial integrability and curved charts. We return to immersed
hypersurfaces in \sref{sec:immersed}.

\section{From flight integrals to algebraic data on lines}\label{sec:flight}

The rational line field $\FF=\C(\LL)$ can be described by a
stereographic parameter for $v$ and coordinates for the offset
$W=x-(x\cdot v)v\in v^\perp$. In particular it is a rational function
field. We first justify its use even with smooth position coefficients.

\begin{lemma}\label{lem:poly}
A unit polynomial flight integral of velocity degree at most $m$ has a
representative polynomial in $(x,v)$ of degree at most $m$ in each
group of variables, constant along entire oriented lines.
\end{lemma}
\begin{proof}
Separate the two velocity parities and homogenize each using $v^2$.
Free transport holds for both and now extends to every velocity. For
a part of homogeneous velocity degree $p$, let $T(X,v)$ be the Taylor
term of position degree $j$ at any interior point. Then
$DT=0$, $D=v\cdot\partial_X$. Make monomials orthogonal of squared
norm the product of exponent factorials. With $E$ denoting Euler
operators,
\[
 D^*=X\cdot\partial_v,\qquad [D,D^*]=E_v-E_X,\qquad
 \norm{D^*T}^2=(p-j)\norm T^2.
\]
Thus all derivatives of order $p+1$ vanish. The local polynomials
coincide on the connected domain and the transport identity is polynomial.
\end{proof}

\begin{lemma}\label{lem:smooth}
A smooth function satisfying a nonzero polynomial equation in its
arguments and value is real analytic.
\end{lemma}
\begin{proof}
Replace the polynomial by its square-free part in the height variable
over the rational function field, clearing denominators. The equation
still holds by continuity from the generic set. Write it as $R(x,f)=0$.
A polynomial combination of $R,R_z$ is a nonzero polynomial $\Delta(x)$,
by the Euclidean algorithm. Center at zero. On the formal Taylor root
the series for $R_z$ has finite order $m$ by this identity. Truncate
the Taylor root through degree $L-1$, $L>m$, obtaining $p$. Substitute
$x=ta$, $z=p(ta)+t^L u$ and divide by $t^{L+m}$. There are no negative
powers. The formal equation gives the required divisibility of the
constant term. At $t=0$ the linear coefficient is the initial form
of $R_z$ evaluated at $a$. Higher terms have order at least $2L$
before division. Near a real $a$ with nonzero slope, implicit uniqueness makes
the smooth quotient $(f(ta)-p(ta))/t^L$ analytic in $(t,a)$, and smooth
extension follows by Taylor's integral remainder.

Hence on a fixed real box the homogeneous Taylor terms of degree $j$
are bounded by $C^{j+1}$. This bound stays exponential on the complex
unit polydisc. To see this, interpolate at $j+1$ equally spaced nodes in each real
interval. For length $l$ and nodes bounded by $B$, the sum of absolute
basis values in one variable is at most
$(1+B)^j(j/l)^j 2^j/j!$ for $j\ge1$. Thus the Taylor series converges
in a ball and agrees with $f$ on an open cone there. Join an agreement
point in that cone with $\Delta\ne0$ to any point of the ball by a
segment. Along it $\Delta$ is not identically zero, so the same rescaling
in one variable proves analyticity at every point of the segment. This
extends agreement throughout the ball.
\end{proof}

\begin{proposition}\label{prop:flight}
Every finite list in class \textup{(ii)} is locally analytic in flight
coordinates and determines a finite extension of $\FF$. Its algebraic
relations continue throughout the connected interior unit phase space.
\end{proposition}
\begin{proof}
In a small flight box use the two intercepts $y,z$ on distinct parallel
sections as coordinates. At fixed $y$ a scalar integral $F$ is algebraic
in $z$ because the velocity is the normalized difference. The converse
holds by evaluation at the other section. By \lref{lem:smooth} there is
separate analyticity. For each integer $m$ the condition on $y$ that
the functions $z^\alpha F^j$, $|\alpha|+j\le m$, be linearly dependent
in $z$ is closed since all square evaluation determinants vanish. The union
of these closed sets covers the box. By Baire's theorem one $m$ works
on an open box. Choose a nonzero evaluation minor of maximal size there,
with fixed sample points in $z$. On a smaller box express another column
in that basis. Cramer's rule gives coefficients algebraic in $y$.
The resulting polynomial relation must involve the height since pure
$z$ monomials are independent. Multiplying over conjugates and clearing
denominators gives a nonzero ordinary polynomial equation. Separate
analyticity extends it across the original box, and \lref{lem:smooth}
now gives joint analyticity.

The intercept chart and the unit line chart are algebraic over one
another. Cleared relations in the latter therefore continue by analytic
uniqueness on the interior unit phase space. This asserts a common
algebraic tuple, not necessarily the same determination on separated
intervals of a single line. A finite list of algebraic generators gives
a finite field extension.
\end{proof}

We use two elementary field facts repeatedly. In characteristic zero
derivations extend uniquely through a finite algebraic extension by
implicit differentiation of each minimal equation. Hence independence
and bracket identities pass to conjugate tuples. Also, for algebraic
functions of independent coordinates, differential rank equals
transcendence degree. To see this, complete a maximal algebraically independent
sublist to a transcendence basis. Its differentials span the coordinate
differentials by separability, so are independent by the dimension
count. Differentiating relations then gives the assertion for the list.

\subsection{Which short chains are available?}\label{sec:virtual}
At an elliptic mark (definite second form), nearby successive short
chords are on the locally convex side. If this side is inside the
domain, they are physical. Otherwise we call them virtual. For identities
on whole lines either of the two velocities related by reflection can be
the incoming one, so the same equality holds on virtual chains.
For class (ii) take two small transverse sections along a tangent line,
on opposite sides of the mark and strictly inside the domain. This is
possible because the short chord side is outside. The two analytic
flight functions agree on an open set of nearby lines missing the local
obstacle, hence on a common connected neighborhood of the tangent line.
At each nearby reflection the actual adjacent segments evaluate this
same line germ. It follows that it is conserved also on the virtual
chains, for each fixed length and sufficiently close marks.

On a smooth elliptic patch we need open families of marked
directions for chains of every fixed length. Fix $N$ and a smaller elliptic graph patch.
Use successive horizontal marks $Y-hU,Y$ with $Y$ in the patch, $U$
in an open set of the horizontal unit sphere and $0<h<\epsilon_N$.
After shrinking, the short-gap calculation \eqref{eq:gap} keeps the
next $N$ hits in the patch, all transverse. These are local coordinates
on an open set of real marked initial data $(x,v)$ of dimension
$n+(n-1)+1=2n$, since solving for the preceding transverse intersection
recovers $h,U$. At an inner boundary choose the patch clear of all other
components and shrink $\epsilon_N$ so all these virtual lines lie in
the common two-section neighborhood above. The equalities on the
physical germs then give common joint endpoint values on this same
full-dimensional family.

More precisely, each intermediate line depends locally diffeomorphically
on the initial marked data since projection solves for a transverse hit, and
each reflection is locally invertible. Thus the ordinary loci for all
finitely many lines pull back to dense \emph{open} sets. For class (iii)
the finite joint fibers vary continuously on the simple locus, so
setwise equality on a dense subset of a collision incidence extends
there. For a coherent choice use conservation on every ordinary pair,
also in the reverse direction by involutivity. On the intersection of
the pulled-back open sets the chain therefore has a common joint value
at its ends, and denominators may be cleared before taking limits. No
intersection of merely dense sets, or identification of unrelated
local flight labels, is involved.

\section{A finite contact and its reflection law}\label{sec:contact}

In this section and through \sref{sec:rank} the mirror patch is
smooth. The local argument will later be applied on smooth parts
of a $C^2$ boundary.

\subsection{Finding the contact}
In fixed affine coordinates write a mirror as $z=f(Y)$, and let
$H=f''$, $C=f'''$, $G$ the induced metric in the horizontal variables.
The following alternative uses only jets at real points.

\begin{lemma}\label{lem:flex}
On any prescribed connected component of the elliptic locus of a
compact connected mirror, either there is a point and a complex
direction $U$ with
\begin{equation}\label{eq:flex}
        H(U,U)=0,\qquad C(U,U,U)\ne0,\qquad G(U,U)\ne0,
\end{equation}
or the entire mirror is an ellipsoid. Such an elliptic component exists.
\end{lemma}
\begin{proof}
A containing ball at a contact point gives definiteness by graph
comparison. At a nonumbilic elliptic point where \eqref{eq:flex} fails,
$CG$ vanishes on the complex null cone of $H$. Diagonalize $H$ and
divide in the last variable. The linear remainder vanishes at two
distinct roots for generic other variables, so $H$ divides $CG$.
Over $\R$ the definite form $H$ is irreducible even for $n=2$ and
is not proportional to $G$. Thus $H$ divides $C$. On an open umbilic
patch the normal and immersion satisfy $\dd N=\mu\,\dd X$. Commuting
derivatives makes $\mu$ constant since $n\ge2$. Ellipticity makes it
nonzero, so the patch is spherical and differentiation of its quadratic
equation gives the same divisibility. The condition is closed where
$H$ is invertible, as is seen by the trace formula below. These cases
therefore cover the whole component if \eqref{eq:flex} fails there.

The condition $H\mid C$ says that the trace-free cubic vanishes.
The resulting quadric criterion is the graph form of the classical
Maschke--Pick--Berwald characterization (see, for example,
\cite[discussion preceding Theorem~9]{Minguzzi}). We integrate it
directly in a \emph{fixed} affine graph chart.
Polarization and contraction give, with subscripts denoting derivatives,
\begin{equation}\label{eq:hess}
 \partial_lH_{ij}=a_lH_{ij}+a_iH_{lj}+a_jH_{il},\qquad
 a_l=\frac{\partial_l\log|\det H|}{n+2}.
\end{equation}
Set $b_{im}=\partial_m a_i-a_i a_m$. Commuting the derivatives in
\eqref{eq:hess} yields
\[
 b_{im}H_{jl}+b_{jm}H_{il}-b_{il}H_{jm}-b_{jl}H_{im}=0.
\]
Contracting with $H^{jl}$ gives $nb=\tr(H^{-1}b)H$. Consequently
$g=|\det H|^{-1/(n+2)}$ satisfies $g_i=-ga_i$ and
$g_{ij}=-gb_{ij}=\lambda H_{ij}$. Mixed derivatives give
$\lambda_l H_{ij}=\lambda_i H_{lj}$, whence $\lambda$ is constant.
Locally $g=\lambda f+\ell$ with $\ell$ affine. By \eqref{eq:hess} all
third derivatives of $\lambda f^2/2+\ell f$ vanish. This is a quadratic
equation for the graph with height derivative $g\ne0$.

At a centered horizontal tangent plane its normalized equation is
$z=Q_2(Y)+z\ell_1(Y)+a z^2$, with $Q_2$ definite and $\ell_1$ linear.
The homogenized matrix is nonsingular since the homogenizing variable
pairs with $z$. Two such equations on a common patch coincide. Their
two-jets fix $Q_2$, and subtraction and division by $z$ would otherwise
give a plane. Hence there is one quadric on the component. Its second
form is everywhere nonsingular since on a tangent hyperplane to the homogeneous
cone the radical of the polar form is just the radial line, removed
by an affine slice. At a limit point the two-jets still agree, so the
elliptic component is also closed. The mirror is a whole compact affine
component by openness and compactness. Diagonalizing the quadratic part
and completing squares leaves only an ellipsoid. Indeed a kernel direction
gives an unbounded graph and an indefinite part gives unbounded sheets.
\end{proof}

Condition \eqref{eq:flex} describes ordinary order-three contact of a
nonisotropic tangent line. Multiplication of a defining function by a
unit and regular reparametrization of the line preserve this order.
This observation will also allow projective changes of chart.

\subsection{The weighted law}
At the point of \eqref{eq:flex} choose a complex orthonormal tangent
frame with first vector the normalized contact direction. This is a
linear change on Taylor coefficients, not a complex extension of a
smooth mirror. Write the coordinates as $(x,y,z)$, with $x,z$ scalar,
$y\in\C^{d-2}$. Now $f(0)=\dd f(0)=0$ and
$f(x,0)=cx^3+O(x^4)$, $c\ne0$. Parametrize the lines by
\begin{equation}\label{eq:dilate}
 (ts,t^3(A+sD),t^3(J+sM)),\qquad
 \Phi_t(s;A,D)=t^{-3}f(ts,t^3(A+sD))=cs^3+O(t).
\end{equation}
Each coefficient is polynomial in the displayed parameters. At a mark
$s=b$, $J=\Phi_t(b;A,D)-bM$. There $f_x=3ct^2b^2+O(t^3)$,
$f_y=O(t)$. For $V=(1,t^2D,t^2M)$ and $\nu=(-f_x,-f_y,1)$,
\[
 \nu\cdot V=t^2(M-3cb^2)+O(t^3),\qquad \nu^2=1+O(t^2).
\]
Reflect, divide by the new first component $1+O(t^4)$, and keep the
mark fixed. The result is
\begin{equation}\label{eq:reflect}
 \begin{split}
 D'&=D+O(t),\qquad A'=A+O(t),\\
 M'&=6cb^2-M+O(t),\qquad J'=\Phi_t(b;A',D')-bM'.
 \end{split}
\end{equation}
No invariant two-plane in the actual billiard is assumed. The next
mark $e$ solves the divided equation
\[
 \frac{\Phi_t(e;A',D')-\Phi_t(b;A',D')}{e-b}=M',
\]
regular also on the diagonal. At $t=0$ the earlier pair $a,b$ gives
$M=c(a^2+ab+b^2)$, so this equation becomes
\begin{equation}\label{eq:rec}
                      e^2+be+a^2+ab-4b^2=0.
\end{equation}
Each simple root lifts uniquely coefficient by coefficient, since at
each step the new unknown is multiplied by the same nonzero derivative.

\subsection{Continuation and density for the cubic}
Start at $s_0=br$, $s_1=b\ne0$. For $u=s_{i-1}/s_i$ the two choices are
\begin{equation}\label{eq:words}
 w_\pm(u)=\frac{-1\pm\sqrt{17-4u-4u^2}}2,\qquad
 s_{i+1}=s_iw_\pm(u),\qquad T_\pm(u)=1/w_\pm(u).
\end{equation}
A word of length $N$ prescribes $N$ signs, and hence the last pair
$s_N,s_{N+1}$. A pair $(Bu,B)$ determines the last scalar line by
\begin{equation}\label{eq:secant}
              M=cB^2(u^2+u+1),\qquad J=-cB^3u(u+1).
\end{equation}

\begin{lemma}\label{lem:orbit}
For every fixed depth the words form one continuation orbit in the
complex $r$-plane off a finite set, even after further finite deletions.
At $0<r<1$ there are $2^N$ distinct last ordered pairs and at least
$2^{N-1}$ distinct last lines.
\end{lemma}
\begin{proof}
Use the positive square root on $I=(-1/2,1)$. There $w_+>1$,
$w_-<-2$, and the maps $T_\pm$ are injective with disjoint images in $I$.
The final ratios are distinct. Of the roots $a,b,-a-b$ of a secant
with $a/b\in I$, the first has uniquely smallest modulus, and the
three are distinct. A last line therefore allows at most two ordered
pairs from the list.

For fixed depth delete the exceptional values where a ratio or step
is zero, infinite or branched or an intersection is multiple. The
deletions are finite by tracing backwards in
$u^2+u+w^2+w=4$. To prove transitivity induct on depth. Prescribe the
last parent ratio $r_N=\rho=(-1+3\sqrt2)/2$, a simple discriminant
zero, and work backwards by $r_i=w_+(1/r_{i+1})$. All earlier ratios
are strictly between $1$ and $\rho$, and the derivatives of these
inverse steps are finite and nonzero since $2u+1$ and $2w+1$ do not
vanish there. This prefix is regular on a small disk in $r_1$ and its
last discriminant has a simple zero at the center. A small circle fixes
the prefix and interchanges its children. Transport the circle to the
base point along a path avoiding the finite exclusions. By induction
the parents form one orbit, and a swap over one parent suffices for
transitivity on the children. No assertion about independent swaps is
needed.
\end{proof}

\begin{lemma}[Density of last lines]\label{lem:density}
At any fixed $0<r<1$, $b\ne0$, the union over all positive depths of
the last lines is Zariski dense in the $(J,M)$ plane. The same holds
for the corresponding germs at generic input parameters, over any
extension of the coefficient field containing the germs.
\end{lemma}
\begin{proof}
Suppose a nonzero polynomial vanishes there. Give $M,J$ weights $2,3$.
Its top part of weight $m$ becomes $B^m P(u)$ in \eqref{eq:secant},
with $P\not\equiv0$ because the parametrization is dominant, since a generic
cubic secant has three distinct nonzero roots. Take $j$ minus steps
followed by $l$ plus steps. Then $|B|\ge2^j|b|$. Along a subsequence
the ratio just before the plus steps tends to $u_0\in[-1/2,0]$.
For each fixed $l$, dividing by $B^m$ and passing to this same limit
gives $P(T_+^l(u_0))=0$. After one step the ratios lie in $(0,1)$,
where $T_+(u)>u$. Indeed a fixed point would give
$(u+1/u)^2+(u+1/u)-6=0$, and the inequality holds near zero.
This gives infinitely many distinct roots, a contradiction.

For each ordinary degree, evaluation of its monomials therefore has
a nonzero square minor on a finite set of words. The same minor is
nonzero as a germ and remains so on extending scalars. This last
formulation permits coefficients depending on the initial line.
\end{proof}

\section{Transport of identities for smooth mirrors}\label{sec:transport}

The previous orbit matters only if the real collision identities reach
all of it. We prove this without continuing a smooth graph off the real
locus. For a word of length $N$ denote by $L_0,L_N$ the initial line
and the line after reflection at marks $1,\ldots,N$, respectively.

\begin{proposition}[Transport]\label{prop:transport}
Suppose a polynomial identity in the two unit lines $L_0,L_N$ holds on
all sufficiently short real chains near the point of \eqref{eq:flex},
or on a dense subset of these marked data. It holds on the
formal lift of every word of length $N$ in \eqref{eq:words}, with
generic initial data in \eqref{eq:dilate}. The assertion also applies
after clearing rational line denominators.
\end{proposition}
\begin{proof}
First use real horizontal marks $Y-hU,Y$. Reflect the vector
$\big(U,(f(Y)-f(Y-hU))/h\big)$ at $Y$ to $(U',V')$. Solve for $l$ in
\begin{equation}\label{eq:gap}
                 \frac{f(Y+lU')-f(Y)}l=V'.
\end{equation}
At $h=l=0$ the vector is tangent. The derivative in $l$ is
$H_Y(U,U)/2$, and reversal of the conormal component gives
$V'-\dd f_Y U'=hH_Y(U,U)/2+O(h^2)$. Thus $l=h+O(h^2)$.
Iterate with $(Y+lU',l,U')$. At fixed depth these are the actual short
hits on the locally convex side for small positive $h$, by strict local
graph convexity. The discussion of \sref{sec:virtual} applies on either
side.

Expand in $h$ and take Taylor series in $Y$. At each order of $h$ the
recursion uses coefficients in $\C[[Y]][U]$ localized at the normal
square, $H_Y(U,U)$ and any chart components being divided out. At
gap zero all successive marks and directions coincide. For unit lines
also allow the initial length and its inverse, propagated by the
length-preserving reflections. Its initial square is
$U^2+(\dd f_Y U)^2$. Thus a real identity gives zero coefficients for
generic $U$, including after complex change of frame. To see the sign
choice explicitly, the square root at $Y=0$ continues along paths
avoiding $U^2H_0(U,U)=0$. A loop around a simple zero of $U^2$ off
the Hessian cone interchanges the signs. Such a zero exists by
nonproportionality in \eqref{eq:flex} and reality of the forms. The
complement of the exclusions is path connected by complex line segments
with small detours. Equivalently one can start with the two real
orientations. We use normalization near $+1$ in the new frame.

Now set
\begin{equation}\label{eq:twoscale}
 Y=(tb,t^3Z),\qquad U=(1,t^2W),\qquad h=tb\delta,\quad \delta=1-r.
\end{equation}
Let $E$ be the field of meromorphic germs in the generic parameters
$b,Z,W$. Make the first two substitutions in \emph{each separate
coefficient} of $h$ over $E((t))$. In particular
$H_Y(U,U)=6ctb+O(t^2)$ is invertible there. Only then substitute for
$h$, obtaining a series in $E((t))[[\delta]]$. Direct substitution
at $t=0$ in the localized gap coefficients would not be legitimate.
The initial scaled line has $D=W$, $A=Z-bW$ and at $t=0$ its $M,J$
are \eqref{eq:secant} with $B=b$, $u=r$.

Independently, the scaled divided equation at $(t,\delta)=(0,0)$ has
roots $b,-2b$ and derivative $3cb\ne0$ at $e=b$. Choosing this root
at every step gives a joint series in $E[[t,\delta]]$, the all-plus
determination. At $\delta=0$ the repeated mark persists identically,
since the line is tangent. Compare the solutions under the injection
\[
 E[[t,\delta]]\lhook\joinrel\longrightarrow E((t))[[\delta]],\qquad
 \sum_{i,j\ge0} c_{ij}t^i\delta^j\longmapsto
       \sum_{j\ge0}\Big(\sum_{i\ge0} c_{ij}t^i\Big)\delta^j .
\]
No coefficient is lost. In the target $t$ is a unit, and the first
outgoing direction component $U'_1$ is a unit. At the first step
$t(e-b)=lU'_1$ identifies the gap variables after dividing the direction
by $U'_1$. The two divided equations then differ only by a unit and
have the same zero-gap solution modulo $\delta$. Implicit uniqueness in
$\delta$ identifies the lifts, successively at every step. The ordinary
unit endpoint coordinates from the scaled lift have no negative powers
of $t$. Thus the cleared identity, zero in the target, is already zero
in the source.

At each fixed order of $t$ the resulting $\delta$-series is the Taylor
series of an analytic germ in $r$ at $1$ since only model roots, arithmetic
operations and inversion of simple-root derivatives are needed at each
order. This does not imply convergence in $t$. Continue these individual
coefficients first to
$0<r<1$ close to $1$, then along the loops of \lref{lem:orbit}.
All words result, and the first direction component remains $1+O(t^4)$
before renormalization at each step. Only coefficients of the identity,
not the mirror, have been continued.
\end{proof}

\begin{remark}\label{rem:dominance}
The leading input map $(b,r,Z,W)\mapsto(A,D,J,M)$ has full rank
generically by \eqref{eq:secant}. Each output map does too. One can reverse
\eqref{eq:rec} at a simple root, then recover a pair from its secant.
Thus a nonzero line denominator is not identically zero after these
substitutions. For a nonquadric convex table the proof only uses
common values at endpoints of short physical chains. More generally a
containing ball selects an elliptic patch on the domain side of an
outer component. The side cannot change on its elliptic component.
\end{remark}

\subsection{Formal degrees and analytic continuations}
The transport argument also quantifies branching. It is important here
to specify the input field before introducing the gap. For two independent
horizontal marks $Y_0,Y_1$ set
\[
 K_0=\operatorname{Frac}\C[[Y_0,Y_1]],\qquad
 K_1=\operatorname{Frac}\big(\C(U)[[Y,h]]\big).
\]
The substitution $Y_1=Y$, $Y_0=Y-hU$ embeds $K_0$ into $K_1$ since at each
power of $h$ distinct monomials in the difference give distinct monomials
in $U$. Recursion \eqref{eq:gap} in $K_1$ gives horizontal output marks
and final line slopes and intercepts, without unit normalization.

\begin{corollary}\label{cor:growth}
At a contact of \lref{lem:flex} the field degrees over $K_0$ of the
last ordered pair and of the last line after $N$ reflections are at
least $2^N$ and $2^{N-1}$ respectively, allowing infinite degree.
For an analytic graph these bounds also count distinct determinations
of a real short-chain germ at a common complex input.
\end{corollary}
\begin{proof}
A polynomial relation over $K_0$ can be cleared to have two-mark
power series coefficients. They specialize injectively under
\eqref{eq:twoscale} since the weight-$(1,3)$ parameters of the two marks are
$(br,Z-b\delta W;b,Z)$, free for $b\delta\ne0$. The least-weight
nonzero part of a coefficient cannot disappear. The proof of
Proposition~\ref{prop:transport} carries the relation to every lift,
since a coefficient of fixed weight uses only finitely many input
monomials. A generic constant linear combination of the output coordinates
separates the finitely many distinct tuples of \lref{lem:orbit}, by
avoiding their equality hyperplanes. An equation of smaller degree for
that combination would have too many roots. This is a degree statement
over $K_0$, not over the field already containing the gap solutions.

For an analytic graph continue the zero-gap implicit germs in $(Y,U)$
where the normal square, direction square and $H_Y(U,U)$ are nonzero.
In a small complex graph ball times direction space, complex segments
with detours around isolated zeros join real elliptic data to the
scaled data of \eqref{eq:twoscale} at small fixed $t\ne0$. Uniqueness
glues the germs along this compact path, so a common sufficiently small
nonzero gap works throughout. These are paths in two marks, since at
fixed nonzero $h$ their difference recovers $U$. Near $r=1$ the joint
all-plus solution agrees with this germ. Its successive scaled gaps
are $1-r$ times units by \eqref{eq:gap} at fixed $t$ and
\eqref{eq:rec} at $t=0$. Thus one can move off the diagonal to fixed
real $r<1$ close to $1$. The finite collection of model loops needed
at depth $N$ has compact lifts with simple roots. Implicit continuation
along these lifts persists for sufficiently small $t\ne0$, as do the
separations by leading coefficients. This proves the count at the
common complex input, without requiring a return path for every branch
to the initial real marks.
\end{proof}

\section{Initial forms and the loss of a symplectic pair}\label{sec:rank}

Write $z=(A,D,J,M)$ for the line chart given by representative
$P=(0,A,J)$, $v=(1,D,M)/\sqrt{1+D^2+M^2}$, with root $+1$ at zero.
The dilation $\delta_t$ multiplies offsets by $t^3$ and slopes by $t^2$.
The symplectic form has expansion
\begin{equation}\label{eq:form}
 \delta_t^*\omega=t^5(\omega_0+O(t)),\qquad
 \omega_0=\sum_{j=1}^{d-2}\dd D_j\wedge\dd A_j+\dd M\wedge\dd J,
\end{equation}
by direct differentiation of the unit normalization.

\subsection{Ramification and independent initials}
For a finite algebraic tuple take all its embeddings over $\FF$. On a
small generic box in $z$, each entry at $\delta_t z$ has a Laurent
series in $t^{1/e}$ with analytic coefficients, for a common integer
$e$. Here is a justification including possible ramification at the
contact. A generic constant linear combination separates the finitely
many conjugate tuples and generates the field. Indeed interpolation at its
distinct values expresses the entries with coefficients fixed by
conjugation. In a cleared equation for this generator avoid the zeros
of the first nonzero dilation coefficients of the leading coefficient
and discriminant. Over a small simply connected box and a punctured
disk the simple roots form a finite covering. The substitution $t=s^e$
kills its cyclic monodromy. Dividing by the leading coefficient, the
bound $1+\max|a_j|$ for roots of a monic polynomial with lower
coefficients $a_j$ gives at most a uniform pole. Laurent expansion
follows by the Cauchy formula. The same reasoning applies to the
finitely many entries, or to rational expressions in the generator.

For a nonzero element $F$ write $\nu(F)$ for its first exponent in $t$
and $f$ for its first coefficient on one embedding. The order is finite
by injectivity and the open chart image. The least-order terms in a
cleared scalar equation show that $f$ is algebraic over $\C(z)$.
Replacing $t$ by $t\lambda$ for $\lambda$ near $1$ shows that $f$ is
weighted homogeneous of weight $\nu(F)$, as no local sheet permutation
occurs. Substitution of $z+O(t)$ in scaled coordinates preserves this
initial at generic $z$. All differentials in the next argument are in
$z$ after pullback, not in $t$.

The next lemma is a weighted, sheetwise form of the initial-term
argument of Ziglin~\cite{Ziglin}. We include the proof to account for
fractional orders and the Poisson rank.

\begin{lemma}\label{lem:initials}
On each embedding separately, an independent tuple $F_1,\ldots,F_k$
can be replaced by polynomials in that tuple with independent initials.
If its Poisson matrix has rank $2s$, the matrix of the new initials
with respect to $\omega_0$ has rank at most $2s$.
\end{lemma}
\begin{proof}
Use the minimum order of the coefficients of a form. The defect
\[
 \Delta=\nu(\dd F_1\wedge\cdots\wedge\dd F_k)-\sum_i\nu(F_i)
\]
is nonnegative and belongs to $e^{-1}\mathbb Z$. If the initial
differentials are dependent, choose a nonzero polynomial relation of
least total degree among the initials, using the field facts in
\sref{sec:flight}. Each weighted piece separately vanishes by dilation,
so use one such piece $P$ of weight $w$. For some $i$ its partial
$P_i$ is nonzero, and $P_i(f)\ne0$ by minimality. Replacing $F_i$ by
$P(F)$ increases its order beyond $w$, while the wedge is multiplied
by $P_i(F)$ of order $w-\nu(F_i)$. The new wedge is nonzero and
$\Delta$ drops by at least $1/e$. This terminates even for negative
orders or constant initials.

Polynomial replacement cannot increase bracket rank. For the replaced
list, multiply its pulled-back bracket matrix on both sides by
$\operatorname{diag}(t^{-\nu(F_i)})$ and overall by $t^5$.
Equation~\eqref{eq:form} gives the initial bracket matrix as the limit.
Its rank bound follows by minors.
\end{proof}

If all these independent initials are algebraic over $\C(A,D)$, they
depend locally only on those variables. Their Hamiltonian vectors span
a $k$-plane in symplectic dimension $2(d-2)$. Its radical has dimension
at least $k-2s$ and lies in the orthogonal of dimension $2(d-2)-k$.
This proves \eqref{eq:rank} in that case.

\subsection{A joint test over all sheets}
Suppose \eqref{eq:rank} fails. By the preceding argument \emph{each}
embedding $\sigma$ has a polynomial test in the original entries whose
initial is not algebraic over $\C(A,D)$. Make a finite list $P_j$ of
these tests. For each take a polynomial $R_j(L,T)$ in line coordinates
and $T$, nonzero over $\FF$, vanishing on $P_j(F)$ on every sheet,
multiplying equations for different components if needed. For
independent indeterminates $q_j$ every short chain satisfies
\begin{equation}\label{eq:norm}
 \prod_\sigma\left(\sum_j q_j
 R_j\big(L_N,P_j(F^\sigma(L_0))\big)\right)=0.
\end{equation}
Indeed one incoming joint value also occurs at the output. The left
side is rational in the lines, being a field norm or a product of norms.
In particular we have not assumed that the coefficients of a minimal
equation are preserved at a single reflection.

Clear the denominators and apply Proposition~\ref{prop:transport}.
By Remark~\ref{rem:dominance} those denominators are nonzero generically.
Use the same incoming expansions at generic $(b,r,Z,W)$ for all words, for which
the scaled input is $z+O(t)$. For each word a factor of
\eqref{eq:norm} must vanish as a polynomial in the $q_j$ over the
field of series with germ coefficients. For that embedding choose its
designated test, of weight $v_\sigma$ and initial $a_\sigma$. In
\[
 R_j\big(\delta_t(A,D,J',M'),\ t^{v_\sigma}T\big)
\]
let $H_\sigma(A,D,J',M',T)$ be the first nonzero coefficient. It is a
polynomial, since the chart normalization has unit constant term.
The actual scaled output has transverse parameters $A,D$ to order zero
by \eqref{eq:reflect}. Taking the indicated coefficient in the vanishing
factor gives
\[
             H_\sigma(A,D,J_N,M_N,a_\sigma)=0
\]
on the model last line. As a polynomial in $J',M'$ the specialization
at $a_\sigma$ is \emph{nonzero}. Otherwise a nonzero coefficient in
$\C[A,D,T]$ would make $a_\sigma$ algebraic over $\C(A,D)$.
Although the successful embedding may change with the word, the product
of these nonzero polynomials over \emph{all} embeddings is one nonzero
polynomial vanishing on every model last line. Let its total degree in
$J',M'$ be $m$ and $q=\binom{m+2}{2}$. At a fixed generic input with
$0<r<1$ and $b\ne0$, \lref{lem:density} gives $q$ words (possibly of
different lengths) for which the square evaluation matrix of all
monomials of degree at most $m$ is invertible. Its determinant is then
a nonzero germ in the incoming parameters and remains nonzero in the
common extension containing the incoming initials. For just these words
take a common germ neighborhood, shrinking away from exceptional loci.
Multiplication of this one matrix by the product's coefficient vector
gives zero, an impossibility. We need neither constant coefficients nor
a regular neighborhood for infinitely many words. This proves
\eqref{eq:rank}, without a common invariant
sheet or a regularity assumption at the complex direction.

\subsection{One prescribed tangent value}
Subtract that value from a polynomial integral $F$. If the result is
nonzero, it is holomorphic in the chart by \lref{lem:poly}, with a
nonzero polynomial initial $f$. The same argument with the sole test
$F$ and $R(L,T)=T-F(L)$ shows that $f$ is algebraic over $\C(A,D)$,
so is a polynomial in $A,D$ alone. At the scaled mark $b$ take the
exact tangent slope
\[
 t^2M=f_{\rm gr,x}+t^2 f_{\rm gr,y}\cdot D,\qquad
 J=\Phi_t(b;A,D)-bM,
\]
where $f_{\rm gr}$ denotes the graph function. Thus $M=3cb^2+O(t)$
and $A,D,b$ are free. Tangent vanishing holds formally. On each real
unit tangent sphere it is a polynomial identity, extended using
stereographic coordinates in a smooth frame and then Taylor expanded
in the mark. Its leading term forces $f(A,D)=0$, a contradiction.
Unlike a meromorphic quotient, the polynomial can be evaluated directly
even on this special incidence. We have proved both obstructions
for smooth mirrors. More locally, on any smooth elliptic patch
under either contrary hypothesis, \eqref{eq:flex} is impossible
throughout, so the patch lies on a nonsingular quadric by the proof
of \lref{lem:flex}. We use this local statement in \sref{sec:regularity}.

\section{Complete polynomial systems}\label{sec:systems}

Consider the whole pencil of boundaries of $\EE(A+qI)$ with $A+qI>0$.
For a parameter $t$ away from the poles put $U_t=(A+tI)^{-1}$ and
\begin{equation}\label{eq:integrals}
 \begin{split}
 (a_t,b_t,c_t)&=(x^TU_tx,x^TU_tv,v^TU_tv),\\
 F_t&=b_t^2+(1-a_t)c_t.
 \end{split}
\end{equation}
These are free-flight invariants by substitution of $x+sv$. At a hit
$a_q=1$ put $n_q=U_qx$ and $M_t=U_txx^TU_t+(1-a_t)U_t$, the symmetric
matrix of $F_t$ in $v$. For $t\ne q$ the identity
$U_t U_q=(U_t-U_q)/(q-t)$ gives
\[
 M_t n_q=U_tx\frac{a_t-1}{q-t}+(1-a_t)\frac{(U_t-U_q)x}{q-t}
         =\frac{a_t-1}{q-t}\,n_q .
\]
At $t=q$ this agrees with the rank-one matrix $M_q=n_qn_q^T$ since
\[
 \lim_{t\to q}\frac{a_t-1}{q-t}=-a'_q=|U_qx|^2,\qquad
 M_q n_q=|U_qx|^2 n_q .
\]
Thus reflection
preserves the entire family. Its half-gradients in $x,v$ are
$b_tU_tv-c_tU_tx$ and $b_tU_tx+(1-a_t)U_tv$. In the antisymmetrized
cross product substitute the same resolvent identity. After multiplication
by $s-t$ the expression is
\begin{align*}
 &[b_t(1-a_s)-b_s(1-a_t)](c_t-c_s)+(b_tc_s-b_sc_t)(a_t-a_s)\\
 &\hspace{35mm}+[(1-a_t)c_s-(1-a_s)c_t](b_t-b_s)=0.
\end{align*}
This proves commutation, also on the reduction.

Diagonalize $A$ and group equal eigenvalues into $r$ blocks of sizes
$m_i$. Use the coefficients of the simple-pole terms at any $r-1$ of
the distinct poles of $F_t$. In each block, numbering its coordinates
locally, adjoin
\begin{equation}\label{eq:chain}
 C_j=\sum_{1\le l<h\le j} L_{lh}^2,\qquad 2\le j\le m_i.
\end{equation}
The block normal is radial, so reflection preserves each block
momentum. Bracketing with $L_{lh}$ acts by simultaneous infinitesimal
rotation of $x,v$ in those coordinates, by the canonical formula.
Each larger sum is invariant under every smaller rotation, and $F_t$
is block invariant. This proves all remaining commutations.

For independence take the velocity in the first direction of each
block, with squared speeds $p_i>0$ summing to one. Take the position
in the remaining directions, with small nonzero entries. At fixed
$p_i$ the prefix sums are $p_i$ times cumulative position squares,
triangular coordinates on each chosen orthant. Here $b_t=0$, so the
simple-pole coefficients equal $p_i$ plus terms linear in the block
position squares with smooth speed-dependent coefficients. At zero
prefix totals their speed differential has rank $r-1$, and this
persists for small positive totals. Thus the rank is
$r-1+\sum_i(m_i-1)=d-1$ on a generic line, hence generically on any
open line set, whether or not the test representatives belong to the
table. This proves the converse in Theorems~\ref{thm:main}
and~\ref{thm:shell}.

\section{Gruber's theorem on compact support caustics}\label{sec:support}

We first identify the support assertion of \tref{thm:caustic} with
Gruber's theorem~\cite[pp.~185--186]{Gruber}, then give an alternative
proof directly in dimension $d$. Write $S=\partial\Omega$,
$H=\operatorname{aff} K$, $m=\dim H$.

\subsection{Equivalence of the two formulations}
At a tested mark $x$ use its supporting outward unit normal $N$,
$E=N^\perp$, and write
\begin{equation}\label{eq:persp}
 t=N\cdot(x-y)>0,\qquad y=x+t(w-N),\qquad
 W_x=\{w:y\in K\},\qquad h(a)=\max_{w\in W_x} a\cdot w
\end{equation}
for $a\in E$. The depth $t$ is uniformly bounded below by strict
containment. Perspective takes convex combinations to combinations
reweighted by the positive depths, reversibly, so $W_x$ is compact
convex. A maximizing $y$ for $a\ne0$ lies in the supporting plane through
$x$ normal to $a+h(a)N$. Thus its line misses the ambient interior of
$K$. Reflecting the line and directing it inwards gives slope $-w$, and
the test requires only that this line meet $K$. Hence $h(-a)\ge h(a)$
and conversely, using the same $N$ throughout. Separation gives
\begin{equation}\label{eq:sym}
                           W_x=-W_x,\qquad h\ge0.
\end{equation}
This is axial symmetry of the solid sight cone, Gruber's criterion
\cite[(8), p.~189]{Gruber}. It would have sufficed to test one maximizing
point for each $a$.

Let tested $x_j$ tend to any regular mark $x$ (unique supporting unit
normal). Every subsequential limit of the chosen normals supports at
$x$ by the support inequalities, so $N_j\to N_x$. By the depth bound
the maps $y\mapsto N_j+(y-x_j)/(N_j\cdot(x_j-y))$ converge uniformly
on $K$ in ambient coordinates. Thus \eqref{eq:sym} passes to $x$ even
if the dimension changes. The tested marks need not themselves be
regular. Conversely the regular marks are dense by local convex graph
charts and almost-everywhere differentiability. Gruber's symmetry there
reflects \emph{every} line meeting $K$ to one meeting $K$, even through
the relative interior of a flat body. This gives our dense-mark test.

The conclusions agree as well. For outer shape $A$ let
$a_*=\lambda_{\min}(A)$. Gruber's interior confocal solids correspond
to $D=A-\mu I>0$ in \eqref{eq:focal}. His additional caustic is
\[
 \bigcap_{0<\mu<a_*}\overline{\EE(A-\mu I)}
              =(A-a_* I)^{1/2}\B .
\]
Indeed $\sum_i x_i^2/(a_i-\mu)\le1$ in an eigenbasis forces every
minimum-block coordinate to vanish as $\mu\uparrow a_*$. On the
remaining coordinates the limiting inequality is necessary and
sufficient by monotonicity. This is exactly singular $D$, including
$D=0$, as in \cite[(20)--(21), p.~193]{Gruber}.

\subsection{Regularity from the sight cone}
For the alternative proof work on $S$ for $m=d$ and on $S\setminus H$
otherwise. In the latter case $H$ meets the interior of the table, so
the working set is dense by radial projection from a point of $K$.

There is in fact a canonical locally Lipschitz normal on the working
set. Form the truncated cone
\[
       K_x=\{r(y-x):r\ge0,\ y\in K\}\cap\B.
\]
It has dimension $d$ or $m+1$, respectively, in its span. At tested
points \eqref{eq:sym} implies that its relative volume centroid points
along $-N$ and is nonzero by strict separation. In smooth local frames
of the spans the cones vary locally Lipschitz continuously in Hausdorff
distance. Parametrize them by $s(y-x)/|y-x|$, $0\le s\le1$. For proper $H$
use a basis of $H-H$ and the normalized perpendicular displacement from
$H$. A nondegenerate simplex persists locally, giving an inscribed ball
of uniformly positive relative radius. For convex sets at distance
$\epsilon$ with such radius $r$, the symmetric difference has volume
$O(\epsilon)$ since adding an $\epsilon$-ball lies in the dilation by
$1+\epsilon/r$ about an inball center. The volumes and first moments
are therefore locally Lipschitz. The centroid never vanishes, since
any supporting normal at $x$ strictly separates the nonzero directions
from its tangent plane. Normalizing gives the claimed extension. It
supports by passage to the limit, and \eqref{eq:sym} extends with it.

This makes $S$ locally $C^{1,1}$. Indeed in the direction from an
interior ball center to a mark, nearby parallel lines have unique upper
endpoints and nearby supporting normals have component bounded below
in that direction by the ball inequality. The two supporting inequalities
at any two endpoints bound the height increment between the proposed
linear increments. The slopes are bounded, then continuous, hence give
the derivative of the graph, locally Lipschitz by the same bounds.

We record the differentiability fact needed here. In a chart a Lipschitz
map is differentiable on a dense set, in fact almost everywhere. For a
scalar component take directional derivatives in every rational direction.
They exist almost everywhere by absolute continuity on lines and Fubini.
Each equals the corresponding linear combination of the coordinate
derivatives almost everywhere, since integration by parts on lines gives equal
integrals against every smooth compactly supported test function, which
determines a locally bounded function up to a null set (approximate box
indicators and use iterated one-dimensional differentiation of integrals).
Intersect these countably many full-measure sets. A finite net of the
normalized rational directions and the Lipschitz bound then give the
linear approximation uniformly in unit directions, proving the claim.

\subsection{The quadratic perspective law}
At a point of differentiability of $N$ put $A=\dd N|_E$. As a bilinear
form it is minus the Hessian of the concave graph divided by its normal
factor, so is positive semidefinite. Symmetry at a differentiability
point of the gradient follows by integrating the gradient around small
squares and retaining the linear term.

Move $x$ with velocity $u\in E$, projecting the fixed $a$ to the moving
tangent space, so $a'=-N(a\cdot Au)$. At a fixed maximizing $y$ the
derivative of $a\cdot(y-x)/t$ is
\begin{equation}\label{eq:depth}
                       (a+h w)\cdot Au-a\cdot u/t.
\end{equation}
The right derivative of the maximum is the maximum of these derivatives
over the maximizing set. Fixed maximizers give the lower bound and a
convergent subsequence of new maximizers gives the upper bound by the
uniform first-order expansion on the compact set. If $Au=0$ for some
$u\ne0$, the right derivatives for $a=u$ and $a=-u$ have strictly
opposite signs for \emph{all} maximizing depths. This contradicts
\eqref{eq:sym}. Thus $A>0$ at every such point.

For $a\cdot u=0$ put $b=Au$. The two opposite maximizing faces in
$W_x$ are negatives of one another, although the depths need not agree.
Equality of the derivatives yields
\begin{equation}\label{eq:faces}
 \max_{a\cdot w=h}(a+hw)\cdot b
   =-\min_{a\cdot w=h}(a+hw)\cdot b\ge0,
 \qquad a\cdot A^{-1}b=0.
\end{equation}
At fixed $x$ move $a$ on $a\cdot A^{-1}a=1$ with velocity $b$. The
right derivative of $|a|^2+h(a)^2$ is twice the maximum in
\eqref{eq:faces}, since $h\ge0$. A continuous function with nonnegative
right derivative is nondecreasing. To see this, add $\epsilon$ times the parameter,
so a maximum on any closed subinterval occurs only at its right end,
then let $\epsilon$ decrease to zero. Reverse the paths as well. The
level is connected since $n\ge2$, and homogeneity gives
\begin{equation}\label{eq:perspell}
             h(a)^2=a\cdot G_x a,\qquad G_x=\lambda(x)A^{-1}-I\ge0.
\end{equation}
Polarization in a local frame recovers the matrix entries, so
quadraticity extends by continuity to every working mark. By equality of support
functions $W_x=G_x^{1/2}\B_E$, allowing zero eigenvalues. In full
dimension $G_x$ is positive definite.

\subsection{Reconstructing the body from its sections}\label{sec:glue}
If $m<d$, one view from $x\notin H$ suffices. Projection from $x$ is
projectively injective on $H$ since its center is outside the projective
span. Its image of $K$ is an $m$-dimensional ellipsoid by
\eqref{eq:perspell}. Pull its equation back to $H$. A quadratic vanishing
on the boundary of a bounded convex body and nonzero at a relative
interior point has definite quadratic part there. Along every line
through the point the opposite boundary roots force the leading
coefficient to have sign opposite the constant. Completing squares
therefore recovers the ellipsoid, including an interval for $m=1$.
For $m=0$ there is nothing to prove.

Suppose $m=d$. Globally the ellipsoidal views already imply that $K$
is an ellipsoid by Bianchi and Gruber~\cite[Theorem~2, p.~345]{BG} since
every support line of $K$ meets the enclosing surface. Compare also
Berger's dual-section argument~\cite[\S3, pp.~114--115]{Berger}.
We give the local gluing step explicitly because in \sref{sec:flat}
the available viewpoints initially form only a set of positive
measure, which need not meet every support line. Translate an interior point of $K$ to zero. In the
dual projective coordinates $[p:\eta]$ let
\[
  K^\circ=\{p:p\cdot y\le1\ (y\in K)\},\qquad H_x:\ p\cdot x=\eta.
\]
At $\eta=1$ on $H_x$, write $p=a+sN$. Membership in $K^\circ$ says
$s\ge h(a)$ by testing $p\cdot(y-x)$. The section boundary has equation
\begin{equation}\label{eq:section}
                       q_x=s^2-a\cdot G_x a=0.
\end{equation}
There is no other projective branch. For $s>0$ a nonzero null covector
supports $K$ at height $\eta>0$, and for $s<0$ negate it. The section
is bounded and contains $N/(N\cdot x)$ in its relative interior. Thus
it is an ellipsoid by the opposite-root argument.

\begin{lemma}[Gluing dual sections]\label{lem:glue}
On any connected open patch of marks with sections as above there
is one homogeneous quadratic form, unique up to scale, restricting to
a nonzero multiple of $q_x$ on every $H_x$.
\end{lemma}
\begin{proof}
If the affine line through $x,y$ misses $K$, then $H_x\cap H_y$ meets
the interior of $K^\circ$ at $\eta=1$. To see this, project along the line, strictly
separate the projected point from the projected compact convex set, and
normalize to value one. The same holds for a plane missing $K$. Thus
on that pair intersection the two forms are proportional and nonzero since
they cut out the same full relative ellipsoid of dimension $d-2\ge1$.
A quadratic vanishing on its boundary is proportional to its equation,
by transforming to the unit sphere and testing opposite points and all
unit vectors. Two endpoints suffice in dimension one. For three marks
spanning a plane missing $K$, evaluation at a common interior point
makes these scalars consistent.

Near a mark $x_0$ choose three reference marks so every triple among
the four is noncollinear and spans a plane missing $K$. Indeed lift
three small simultaneously scaled vectors from a tangent two-plane,
chosen together with zero so no three are collinear. The limiting
planes lie in the supporting plane separated from $K$. The conditions
persist for $x$ near $x_0$ in place of $x_0$. Rescale the reference
forms to agree on their pair intersections. A unique quadratic extends
them. Use the three independent defining forms of the reference
hyperplanes as the first three coordinates. Every quadratic monomial
misses one of these coordinates and the specified coefficients agree.
Rescale $q_x$ by triple consistency. On $H_x$ the difference vanishes
on three distinct hyperplanes and so is zero by degree. On overlapping
neighborhoods choose three new references in the overlap. The nonzero
pair restrictions and uniqueness give equality up to one scalar.
Connectedness proves the assertion.
\end{proof}

Every point of $\partial K^\circ$ lies in some $H_x$, since its support
plane meets $K\subset\Omega$ and thus meets $S$. The global quadratic
therefore vanishes on $\partial K^\circ$, making it an ellipsoid by the
opposite-root test at an interior point off the quadric. Polarity gives
an ellipsoid $K$ as well. Indeed if the polar has center $b$ and shape $F>0$,
the double polar inequality is $b\cdot y+\sqrt{y^TFy}\le1$. Since
$b^TF^{-1}b<1$, squaring gives a definite ellipsoid with no extra
branch. Equality with the double polar follows by separation.

\subsection{Recovering the outer pencil}
Recenter so $K=D^{1/2}\B$. Supporting covectors through $x$ form the
null cone of $L=xx^T-D$, since $|p\cdot x|=\sqrt{p^TDp}$, including
planes containing $K$. By \eqref{eq:sym} the cone is invariant under
reflection in $N^\perp$. For $D>0$ the inertia of $L$ is $(1,d-1)$
by exteriority and congruence. For $m<d$ and $x\notin H$ the inertia
modulo the radical is $(1,m)$, using the independent variables $x\cdot p$
and the $m$ components of $D^{1/2}p$. For $m\ge1$ a form with this same
cone is proportional. Set the positive coordinate to one, vary the
negative coordinates over their unit sphere and the radical freely.
The sphere test kills all remaining coefficients, including the mixed
radical terms. Since $N^TLN>0$ by strict separation, evaluation at $N$
makes the factor one, even in signature $(1,1)$. Thus $LN=\mu N$ with
$\mu>0$. For a point body symmetry directly puts $x$ along $N$, giving
the same conclusion. Consequently
\begin{equation}\label{eq:pencil}
       (D+\mu I)N=(N\cdot x)x,\qquad x^T(D+\mu I)^{-1}x=1.
\end{equation}
The last equation determines $\mu$ smoothly in $x$, with derivative
in $\mu$ equal to $-|(D+\mu I)^{-1}x|^2$. Its fixed-parameter spatial
gradient is parallel to $N$, so $\mu$ is locally constant on the working
set. Radial projection from zero shows that set is connected unless
$m=d-1$, when its two components have intersecting closures. At a common
point the equation has at most one positive solution. Continuity and
radial projection prove \eqref{eq:focal} everywhere.

Conversely \eqref{eq:focal} gives the eigenvector identity in
\eqref{eq:pencil}. In the variable $s$ for $p=a+sN$ the two roots of
$p^TLp=0$ are $h(a)$ and $-h(-a)$ by the two support inequalities.
The roots are symmetric since the mixed term vanishes and $N^TLN>0$,
also for a double root. Thus $W_x=-W_x$ at every mark, exactly the
required reflection property. This proves the support part of
\tref{thm:caustic}.

\begin{remark}
For an arbitrary compact set tested only at perspective maxima the
argument determines its convex hull because positive depth weights do not
change the maxima. In full dimension every boundary point of the
ellipsoidal hull must belong to the set by exposedness. Arbitrary
additional interior points cannot be excluded by this test, since the
boundary alone realizes all support contacts. The tangency assertion
requires a different argument, given in \sref{sec:immersed}.
\end{remark}

\section{From completeness to confocal shells}\label{sec:shell}

Suppose $k-s=n$. By the obstruction of \sref{sec:rank}, with
its $C^2$ extension in \sref{sec:regularity}, every boundary
component is an ellipsoid. There are finitely many by compactness and local
charts. Their interiors are nested or disjoint since each surface is
connected and lies on one side of each of the others. In the complement
of the surfaces, each region inside a given ellipsoid and outside its
immediate children is connected, by detouring around the finitely many
disjoint inner bodies, and likewise for the unbounded region. The domain
fills one bounded region, since a proper open subset would have boundary
in it. Thus there is one outer and a collection of disjoint inner bodies.
We must show that an inner tangent line reflects to an inner tangent
line at the outer boundary. Invariance under one reflection is not a
formal consequence of invariance under an iterate.

\subsection{Rational descent at a quadric}\label{sec:descent}
Temporarily center one ellipsoid and write its equation $x^TBx=1$,
$B>0$. A unit line through $P$ with direction $v$ has discriminant
\[
 J_B=(P^TBv)^2+(1-P^TBP)v^TBv.
\]
Write $\mathcal I_B=\{(x,v):x^TBx=1,\ v^2=1\}$ and let
$\pi_B:\mathcal I_B\to\LL$ forget the mark, sending $(x,v)$ to the
oriented line through $x$ with direction $v$. Over the dense open
$v^TBv\ne0$ this map is finite of degree two. Substitute $x=P+sv$
and divide the hit equation by its leading coefficient to get a monic
quadratic in $s$. The signed coordinate $\delta=x^TBv$ satisfies
$\delta^2=J_B$. The cover is unramified off $J_B=0$ on this open.
For $v^TBv=0$ the hit equation may drop degree or vanish identically, so
we assert no global finiteness. The incidence
is irreducible since the two factors, the ellipsoid and
the unit sphere, are irreducible rational quadrics (project from a
point of each). Write $S$ for interchange of the marks, $R$ for
reflection at a mark, and $T=SR$. Then $STS=T^{-1}$, and
\begin{equation}\label{eq:marked}
 v'=v-2\delta\frac{Bx}{(Bx)^2},\qquad
 x'=x+\frac{2\delta}{(v')^TBv'}v',\qquad \delta'=\delta.
\end{equation}
These maps are birational. At real grazing $T$ is analytic, fixes
$\delta=0$ pointwise and has unipotent derivative because its displacement
is divisible by $\delta$, which it fixes.

\begin{lemma}\label{lem:period}
At a fixed point of an analytic map with unipotent derivative, every
finite Taylor jet of the pullback by the $j$th iterate of an analytic
function depends polynomially on $j\ge0$. A periodic meromorphic germ
there is invariant.
\end{lemma}
\begin{proof}
On truncated Taylor polynomials the pullback preserves the order
filtration and on each graded piece acts by a symmetric power of a
unipotent matrix. In triangular coordinates all diagonal entries are
one. The binomial formula for powers of identity plus a nilpotent gives
the polynomial dependence. For a meromorphic quotient $a/b$, take the
jets of $(a\circ T^j)b-a(b\circ T^j)$. They vanish at every multiple
of a period and hence at $1$. Analyticity proves the assertion.
\end{proof}

\begin{lemma}\label{lem:descend}
Let an irreducible algebraic tuple be given on lines. For an unbounded
set of positive integers $N$, suppose there is a nonempty relatively
open set $U_N$ of full-dimensional real transverse marked initial data
in $\mathcal I_B(\R)$ whose short $N$-chains stay in a fixed open patch
of the ellipsoid. On a dense subset of $U_N$ require that the ordinary
fibers at $\pi_B(x,v)$ and $\pi_B T^N(x,v)$ have a common \emph{joint}
value. The open set may shrink with $N$. Then every coefficient of each
scalar monic minimal equation over $\FF$ is a rational invariant of the
whole ellipsoid. For global systems in
\tref{thm:shell} there is a field $K$ of common rational invariants of
all the components over which the tuple is algebraic.
\end{lemma}
\begin{proof}
Pull a scalar minimal polynomial back by $\pi_B$. It and its further
pullback by $T^N$ have a common root on the specified dense subset,
away from coefficient poles. Their cleared resultant vanishes throughout
$U_N$ by continuity, hence identically since a full-dimensional real
incidence patch is Zariski dense by rational parametrization.
Equivalently, the Euclidean algorithm could
not yield a coprime identity over the function field. Factor into monic
irreducibles there. A factor coincides with the $T^N$ pullback of a
factor. Repetition of an ordered pair gives a periodic factor, and its
rational coefficients are invariant by \lref{lem:period} at real grazing.
The deck involution acts transitively on factors since an orbit product
descends to the base and divides the irreducible equation. Since
$STS=T^{-1}$, all factors are invariant. This proves the first claim.

For \tref{thm:shell} the families of \sref{sec:virtual} supply $U_N$
for every $N$, physical on the outer component and virtual on each
inner one. The same global equations work on all components. For a
finite union preserved setwise, instead take the monic polynomial of
the distinct scalar values. Its coefficients are rational by conjugation
and are preserved on the ordinary part of each reflection incidence,
hence identically as rational functions. In either case take $K$ to be
the field generated over $\C$ by these finitely many coefficients.
The equations are separable. We do not need $K$ to be Poisson commutative.
\end{proof}

\subsection{An invariant detecting inner tangency}
Let $D$ denote the tangent-line divisor of an inner ellipsoid. At a real
contact $P=x$ its local equation has
\begin{equation}\label{eq:char}
             \dd J_B=-2(v^TBv) Bx\cdot\dd P\ne0.
\end{equation}
It is irreducible. Indeed over the contact $x$ the unit tangent directions
form a generically irreducible quadric in $d-1\ge2$ coordinates, and
the contact is generically unique. More explicitly, on an open rational
chart of contacts solve the linear tangent constraint for one component.
The remaining nondegenerate quadratic equal to one is irreducible even
over the algebraic closure of the contact field. Special contact fibers
have no larger dimension, since the unit equation on the hyperplane is
never identically satisfied. The unoriented assertion follows also by
using projective tangent directions, a projective bundle. In affine line
charts directions with $v^TBv=0$ require in addition $P^TBv=0$ for
vanishing, so give no extra divisor. The real tangencies are dense in
these algebraic divisors since a smooth real open patch has full dimension
by local analytic coordinates and complexification.

\begin{proposition}\label{prop:detect}
There is a nonzero rational common invariant of \emph{unoriented} lines
whose zero divisor contains $D$.
\end{proposition}
\begin{proof}
Use the field $K$ of \lref{lem:descend}. Suppose every nonzero element
has order zero along $D$, the order being the exponent of a local
defining factor in numerator minus denominator. Then the residue map at
the \emph{generic divisor} embeds $K$ into $\C(D)$ since every element of
$K^*$ is a unit there. This is not evaluation at a point. On a smooth
real patch of $D$ avoid just the poles of the finitely many defining
coefficients and the poles and zeros of their nonzero discriminants.
The scalar roots are then simple analytic germs. Take the entries of
one independent joint branch with isotropic kernel, continued from an ordinary
nearby line by these simple roots. Their joint identities persist.

In the field obtained by adjoining these germs to $K$, take order in
a local defining coordinate of $D$, with meromorphic coefficients along
the patch. It agrees on $K$ with divisorial order. A nonzero algebraic
element of positive or negative order would give in its minimal equation
a unique term of least order (constant or leading, respectively), since
every nonzero coefficient has order zero. Thus the residue map is still
injective on this extension. In particular no nonzero polynomial in the
independent entries vanishes identically on restriction. Their residues
are algebraic over $\C(D)$ and have differential rank $k$ generically
by separability. We have not required simultaneous pointwise regularity
of all elements of either field.

On the other hand the inner reflection preserves the scalar root sets.
At a grazing point it fixes each simple local branch by continuity.
Divide the reflection identity by $\delta$ and let $\delta$ tend to
zero in the marked incidence. Comparing the two lines at the same mark
gives the displacement $(0,-2Bx/(Bx)^2)$ after division. Its contraction
with $\omega$ is proportional to \eqref{eq:char}. Thus the characteristic line $(TD)^\omega$ lies in
$\ker\dd F$ for this branch. Isotropy gives
\[
   (TD)^\omega\subset\ker\dd F\subset(\ker\dd F)^\omega
             =\operatorname{span}\{X_{F_i}\}_{i=1}^k .
\]
The isotropy identity persists here since the restrictions already
have rank $k$ and all larger bracket minors vanish by continuation.
Pairing a nonzero characteristic vector with $TD$ now gives a
nontrivial linear dependence among the restricted differentials.
This contradicts their rank. In particular the argument also works
when the Hamiltonian vectors do not commute.

Take a common invariant $H$ of nonzero order, inverting it if necessary.
The product $H(P,v)H(P,-v)$ has twice the positive order and is still
invariant since \eqref{eq:marked} commutes with reversing the direction at
the mark. It descends to unoriented lines, since normalizing a direction
by a nonzero component leaves just the two signs of a length square
root in passing back to unit directions.
\end{proof}

\subsection{Periodicity and one-step invariance}
Now $B$ is the outer matrix, centered at zero. The inner equation is
$(y-p)^TC(y-p)=1$, $C>0$. Its tangent discriminant is
\begin{equation}\label{eq:inner}
 Q(x,v)=(v^TC(x-p))^2+\big(1-(x-p)^TC(x-p)\big)v^TCv.
\end{equation}
On real oriented lines cutting the outer interior the forward exit hit
defines a section of $\pi_B$ in its unramified locus. On this section
$T$ is an analytic
diffeomorphism, with inverse by the preceding hit. Some positive power
of this map preserves the entire real family of inner tangents. Indeed
that lifted family is a compact connected analytic hypersurface. The
unit tangent fibers of the inner ellipsoid are connected since $d\ge3$.
All its successive images lie in the same finite algebraic zero divisor
of the pulled-back invariant of Proposition~\ref{prop:detect}. A local
isomorphism preserving a rational function preserves its zero divisor,
as seen by cancellation at generic points, even when the function has
indeterminacies. Each image lies in a single irreducible component by
analytic uniqueness on the connected image, and is dense there in the
Zariski topology by dimension. Two have the same closure. Pull back by
the earlier inverse iterate, birational and regular along the real
images. The difference iterate then satisfies $Q=0$ on the family,
so maps it into itself and onto by openness and compactness.

\begin{lemma}\label{lem:complexhit}
Suppose there is a complex outer mark and projective direction with
\begin{equation}\label{eq:special}
 x^TBx=1,\quad x^TBv=0,\quad Q(x,v)=0,\quad
 (Bx)^2\ne0,\quad v^TBv\ne0.
\end{equation}
Then every outer reflection of an inner tangent is an inner tangent.
\end{lemma}
\begin{proof}
Use projective directions, so no restriction on $v^2$ is needed.
Formula~\eqref{eq:marked} works before normalizing $v$. In a direction
chart $\delta'=\delta+O(\delta^2)$. Thus $T$ is a local analytic
isomorphism at this fixed point with unipotent derivative. The analogue
of $\pi_B$ forgetting the mark in projective direction coordinates is
finite on $v^TBv\ne0$ by the same monic quadratic, even at ramification.
Every hypersurface component of $Q=0$ through the point therefore
belongs to the zero divisor of the pulled-back invariant since it projects
to full dimension in $D$, not into a codimension-two exception.

For precision, take rational coordinates on the marked projective
incidence, projecting the quadric from a point on it not in the tangent
plane at $x$ and using affine direction coordinates. After cancellation the
zero divisor has only finitely many irreducible polynomial factors
through the fixed point. The birational map permutes these components because
it and its inverse are local isomorphisms there, so a component cannot
be contracted, and invariance preserves positive order. Some power
therefore preserves the union of the components of $Q=0$ through the
point. In particular $Q\circ T^j$ vanishes on that germ for all
multiples of the power. On each analytic arc in $Q=0$ through the
point its Taylor coefficients are polynomial in $j$ by
\lref{lem:period}. They vanish also for $j=1$.

Here is a direct arc justification, including a singular point. Clear
chart units and take the square-free polynomial for the hypersurface.
In centered coordinates $(y,s)$ choose a generic last axis so its
restriction there is nonzero and the leading coefficient in $s$ is
constant. On $y=ta$ for generic $a$ the discriminant is not identically
zero. The roots near $s=0$ over a punctured disk are simple and tend
to zero. A finite power substitution kills their permutations and
boundedness removes the puncture. They are the required arcs. To see
that these tests suffice uniformly, isolate the roots tending to zero
by a small circle in the $s$-plane free of roots for all small $y$.
On each generic radial disk one can continue the vanishing along all
these roots, detouring around the finitely many discriminant zeros.
No root crosses the circle. Density of such disks and continuity of
the roots as a multiset give vanishing of $Q\circ T$ on the whole germ.

The product of \eqref{eq:inner} on the two lines reflected at the two
outer hits is rational downstairs, being symmetric in the two outer
roots with unnormalized directions. It vanishes on a full-dimensional
part of the irreducible unoriented $D$ by the local finiteness just used.
Hence it vanishes on all real inner tangents. On their connected
oriented family the two factors for entry and exit are analytic. One
must vanish identically, and reversal exchanges them. Both vanish.
\end{proof}

In the case of \lref{lem:complexhit}, Gruber's theorem~\cite{Gruber},
in the form proved in \sref{sec:support}, now gives confocality since
the tested lines for the solid inner ellipsoid are exactly its tangents.
We treat the failure of
\eqref{eq:special} separately. In this step periodicity alone suffices.

\subsection{Exceptional pairs of quadrics}\label{sec:exceptional}
At each real outer mark the restriction of $Q(x,\cdot)$ to the outer
tangent plane must be proportional to $v^TBv$. Diagonalize with this
positive metric. A kernel gives a real zero, and two unequal nonzero
eigenvalues give a complex zero using just those two coordinates with
nonzero $B$ square. Either would yield \eqref{eq:special}.

For this calculation only, transform by $y=B^{1/2}x$ and an orthogonal
change diagonalizing the transformed inner matrix, with entries $h_i$
and center $a$. The condition is scalarity on $y^\perp$ for $|y|=1$.
At $y=e_j$ the off-diagonal entries $h_i h_l a_i a_l$ vanish for
distinct $i,l\ne j$. Hence at most one $a_i$ is nonzero, say $a_1=b$.
For $b=0$, comparison at every axis forces all $h_i$ equal since
$h_j>1$. The original pair is homothetic and shares every principal
two-plane.

If $b\ne0$, comparison at $e_1$ gives $h_2=\cdots=h_d=h$ since $e_1$
is strictly outside the inner body. At $e_2$ we obtain
\[
               h_1(1-h)=h(1-h-h_1 b^2),\qquad h>1,
\]
where the strict inequality follows from nesting of the transverse
widths. In particular $h_1>h$. Completing the square, the inner
defining polynomial is
\begin{equation}\label{eq:shift}
       h(|y|^2-1)+(h_1-h)(y_1-c)^2,\qquad c=h_1 b/(h_1-h).
\end{equation}
Strict nesting gives $|c|>1$. On the complex section $y_1=c$,
$(y')^2=1-c^2$ of the outer sphere, the two gradients are proportional
and both equations vanish. Every tangent direction solves $Q=0$ and
some have nonzero $B$ square in the original coordinates. Hence failure
of \eqref{eq:special} forces $(Bx)^2=y^T\widetilde B y$ to vanish on
this whole section, with $\widetilde B$ the rotated $B$. Testing $y'$
and $-y'$ kills the cross block, and testing imaginary multiples of all real
unit vectors of the required length makes the transverse block scalar.
Undoing the affine substitution, the displacement axis is therefore a
principal axis for both Euclidean ellipsoids. The plane through it and
a transverse principal axis is invariant, with displaced planar centers.

\begin{lemma}\label{lem:planar}
If the tangent family of one ellipse strictly inside another is
preserved by a positive power of the outer billiard, the two ellipses
are confocal.
\end{lemma}
\begin{proof}
Write the outer shape as $A=\operatorname{diag}(a_1,a_2)$,
$a_1\ge a_2>0$. Use signed line coordinates $m(\theta)\cdot x=h$ with
unit normal $m$ and direction its fixed quarter turn. The function
\[
                  \lambda=m^T A m-h^2=\det(A)J_{A^{-1}}
\]
is preserved by \eqref{eq:marked}, the equality following by expansion.
The area form is $\dd\theta\wedge\dd h$ up to sign by the line
primitive. For $0<\lambda<a_2$ there are two circles
$h=\pm\sqrt{m^T A m-\lambda}$. The map preserves each by continuity
from grazing. Preservation of area and $\lambda$ shows that on each it
is a translation in normalized length with density $\dd\theta/|h|$.
Its rotation modulo one is analytic in $\lambda$. Integrate this
density from a fixed angle to its image and divide by the total length.
It tends to zero modulo one at grazing and is never zero inside, since
a transverse reflection changes the oriented line. Thus irrational
rotation levels are dense in the interval. An irrational translation
has dense orbits, since the pigeonhole principle gives nonzero steps
modulo one of arbitrarily small size among its multiples.

The oriented inner tangent family has two disjoint circles, the upper
and lower support graphs. The given power permutes them. Doubling its
exponent if necessary preserves each. Take the upper graph. Strict
nesting makes $\lambda>0$, and the two opposite minor-axis support
offsets sum to the positive width, so at least one is nonzero and gives
$\lambda<a_2$. If nonconstant, its range contains a subinterval
of $(0,a_2)$. At an irrational level the positive power still has dense
orbit, so the closed inner support circle contains an entire level
circle. They must coincide by equal dimension and connectedness, a
contradiction. Thus $\lambda$ is constant. The offsets never vanish
and have constant sign, positive by the width test. The support function is
$\sqrt{m^T(A-\lambda I)m}$, giving exactly the centered confocal ellipse.
\end{proof}

In both exceptional cases the invariant real plane has the property
that its inner planar tangents are precisely its lines tangent to the
inner body. Hence the period already proved restricts to that family.
Lemma~\ref{lem:planar} excludes displaced centers, and forces a
homothetic pair to be round by taking a plane through unequal axes if
any. This completes the proof of confocality. All possible inner shapes
are $A-\lambda I$, $0<\lambda<\lambda_{\min}(A)$. Their bodies are
nested, not disjoint. There is at most one hole. Together with
\sref{sec:systems} this proves \tref{thm:shell}.

\section{Sharp partial ranks and a singular quartic}\label{sec:partial}

\subsection{Rotation blocks}
By \lref{lem:poly}, the linear integrals, apart from constants, are
$(b+Cx)\cdot v$ with $C^T=-C$, the skew condition following from
transport. Reflection invariance says exactly that the field $b+Cx$
is tangent to the boundary. Its Euclidean flow preserves the boundary
by uniqueness and the domain by continuity, hence fixes the volume
centroid. Centering there removes $b$. The linear integrals are
therefore the infinitesimal rotations of the table.

Suppose $\SO(k)$ acts on the first $k$ coordinates, called horizontal,
and preserves the table. Write $L=x_h\wedge v_h$ for the block momenta,
and $C=|L|^2=C_k$ in \eqref{eq:chain}. For $k\ge2$ the differential
rank of $L$ is $2k-3$. Indeed a nonzero simple bivector specifies a
two-plane and a signed area, with $2(k-2)+1$ parameters (use graphs
over a fixed plane). Local orthonormal frames and two vectors realizing
the area give local sections. The bracket matrix has rank $2k-4$ since
infinitesimal rotations move the plane arbitrarily while preserving
area. The largest commuting rank among functions algebraic over the
momenta is therefore $k-1$. In fact after quotienting the covector
space by its one-dimensional radical, an isotropic subspace has at most
half the remaining dimension. The chain \eqref{eq:chain} attains the
bound by the same triangular test as in \sref{sec:systems}. For $k=1$
use the empty chain.

\begin{lemma}[Descent to minors]\label{lem:minors}
Let $2\le k<d$. A polynomial on unit lines algebraic over $\C(L)$ is
a polynomial in the minors $L_{ij}$. A rational function algebraic over
$\C(L)$ is rational in them.
\end{lemma}
\begin{proof}
On a nonzero real fiber the horizontal velocity is nonzero in the
specified plane, the full velocity is on the unit sphere in that plane
plus the complement with a codimension-two subsphere removed, and
horizontal position is determined modulo the horizontal velocity.
Complementary positions are free. This describes a connected fiber and
a submersion, even before quotienting by flight. The vertical derivative
of the polynomial vanishes generically by algebraicity, hence everywhere
on this regular set. Thus the polynomial is constant on fibers. Set the
complementary position to zero and the complementary velocity along a
fixed axis, averaging the two signs of $\sqrt{1-|v_h|^2}$. The result is
an ordinary polynomial in the horizontal pair for $|v_h|<1$. It is
invariant under determinant-one changes of the pair. For each fixed
change test on an open set with both velocities small, then extend the
polynomial identity.

Here is a proof that these invariants are generated by minors. Split by
degrees in the rows $(x_i,v_i)$ and polarize each row, replacing its
homogeneous part by the symmetric multilinear coefficient on copies of
that row. For a multilinear invariant in $N$ rows, diagonal scaling
forces $N=2m$ and bidegree $(m,m)$. The shear generator
$D=\sum v_i\partial_{x_i}$ kills it. On multilinear polynomials this
operator maps bidegree $(m,m)$ onto $(m-1,m+1)$ since its adjoint is
injective on the target by $[D,D^*]=E_v-E_x$ as in \lref{lem:poly}.
The kernel dimension is thus
$\binom{2m}{m}-\binom{2m}{m-1}$. This counts noncrossing pairings of
the ordered rows. Record left and right endpoints as parentheses and
pair by a stack. Reflection of the prefix through the first excess
closing parenthesis counts the bad words. The products of determinants
for these pairings have distinct leading monomials in row order with
$x_i$ before $v_i$, since the left endpoints determine the pairing.
They form a basis of the kernel. Undo the polarization.

For the rational assertion, over the algebraic closure of the generic
momentum field the same fiber parametrization is an open sphere quadric
with affine position fibers. It is irreducible because the sphere equation in
$2+d-k\ge3$ variables is irreducible, and solving for the position on
overlapping nonzero velocity charts gives affine coordinates. Thus the
generic fiber remains irreducible after this scalar extension. A
nontrivial finite separable subextension of its function field over
$\C(L)$ is impossible because tensoring with the algebraic closure would split
the minimal polynomial into distinct linear factors and give nonzero
zero divisors in a domain. This proves rational descent.
\end{proof}

\subsection{Detecting an extra polynomial}
\begin{proposition}\label{prop:excess}
On a convex $C^2$ table invariant under $\SO(k)$, $2\le k<d$, the following are
equivalent.
\begin{enumerate}[label=\textup{(\alph*)}]
\item Every unit polynomial integral is a polynomial in $L$.
\item The maximal commuting polynomial rank is $k-1$.
\item Every rotation-invariant polynomial integral for this block is
algebraic over $\C(C)$.
\end{enumerate}
\end{proposition}
\begin{proof}
The first assertion gives the second by the rank count. It gives the
third since for $k>2$ rotations are transitive on simple bivectors of
fixed nonzero norm, and for $k=2$ the signed area is algebraic over its
square. Restricting to a fixed plane gives the claimed algebraic
dependence.

Choose a point of maximal horizontal radius $R$ and complementary
coordinate $z_0$. The horizontal sphere there has radial normal by
maximality. The open disk it bounds is interior by convexity and the
inward normal at its rim. In each horizontal two-plane through the
axis the equatorial chords follow a round disk billiard. For fixed
$L\ne0$ of norm $\ell<R$ the rotation angle is
$2\arccos(\ell/R)$ up to sign, from the right triangle of the impact
radius. A polynomial integral $F$ is constant on each such circle by
dense irrational rotations and continuity in $\ell$.

For velocity degree $m$ choose the representative of \lref{lem:poly}.
Its common value on the circle, multiplied by $C^m$, is a polynomial
$A(L)$. To see this regard $L=x_hv_h^T-v_hx_h^T$ as a skew matrix.
At closest approach the arguments are $(Lv_h,z_0)$ and $(v_h,0)$ with
$v_h$ unit in the plane. Average over the circle. Odd moments vanish, and
moments of degree $2j\le2m$ are polynomials of degree $j$ in the plane
projection $-L^2/C$, by polarizing the average of $(b\cdot v_h)^{2j}$,
a constant times the projected length to power $2j$.

If (a) fails, $H=C^m F-A(L)$ for a counterexample is nonzero by
\lref{lem:minors}. Average $|H|^2$ over simultaneous horizontal rotations
with normalized invariant volume (the induced matrix Euclidean metric
is invariant). This gives a nonzero real polynomial integral $G$,
since only finitely many coefficients are averaged and rotated copies
are integrals. It vanishes on all equatorial chords. If algebraic over
$L$, then by \lref{lem:minors} it would be polynomial in $L$ and vanish
for all simple bivectors of norm below $R$, hence identically by scaling.
Thus $G$ adds an independent integral to the momenta and commutes with
them by rotation invariance. Both (b) and (c) fail.
\end{proof}

For $k=d-1$ on any convex nonellipsoid, (b) follows from
\tref{thm:main}. In particular the polynomial classification in this
case requires no condition on the equatorial linearization.

\begin{corollary}\label{cor:rational}
On a convex $C^2$ nonellipsoid invariant under horizontal
$\SO(d-1)$, the rational invariant field is $\C(L)$.
All entries of any finite tuple preserved setwise are algebraic
over this field.
\end{corollary}
\begin{proof}
We give the short affine version of the numerator argument
of~\cite{PWrat}. For a rational invariant take its sum and product
with its velocity reversal. These are still invariant. Each is
even, so substituting $v/|v|$ gives a rational function of arbitrary
nonzero velocity (the length radical cancels). Write it in reduced
form $P(x,v)/Q(x,v)$ over $\C$. Both polynomials are homogeneous
in velocity of the same degree and are invariant under $x\mapsto x+tv$.
Indeed by unique factorization scaling acts by a common character
and translation by a common scalar polynomial in $t$ whose product
with the scalar at $-t$ is one. We can omit constant fractions.

On any patch with nonzero second form the two polynomials restrict
to coprime nonzero polynomials in $v$ at a dense set of marks.
Neither can vanish on whole pencils over an open patch by transport.
For coprimality let $Z=\{P=Q=0\}\subset\C^{2d}$, of dimension at most
$2d-2$. The locus of $x$ with fiber dimension at least $d-1$ is
closed by projectivizing in $v$ (for positive common degree).
If it contained an open patch, an irreducible hypersurface $Y$
would contain a smaller smooth patch, and a component of $Z$ of
dimension $2d-2$ would project densely into $Y$ by the fiber dimension
theorem. Translation preserves each component since it acts in a
connected family. Thus at a general $x\in Y$ a $(d-1)$-dimensional
family of vectors $v$ has $x+\C v\subset Y$. They fill the tangent
space densely and force the second form to vanish, a contradiction.

On a coprime pencil reflection therefore acts on both polynomials
by the same sign. On an open planar patch reflection in the affine
hyperplane preserves the fraction on an open set of lines, hence
identically, and unique factorization again gives a common sign.
The two types of patches are dense together. Thus $P^2,Q^2$
restrict to polynomial integrals at unit speed. By
Proposition~\ref{prop:excess} both belong to $\C[L]$.
The original rational invariant is consequently algebraic over
$\C(L)$ and \lref{lem:minors} gives rationality there.
For a finite preserved set use the rational coefficients of the
monic equations of its distinct scalar values.
\end{proof}

\subsection{All intermediate ranks}
Fix $1\le k<d$ and write $e_j$, $j>k$, for the complementary basis
vectors. Start with the unit sphere. On disjoint small caps about
$\pm e_j$ replace its radial function, on smaller caps, by that of the
unit sphere centered at $a=\pm\epsilon e_j$ respectively, using
\[
 r_a(\xi)=a\cdot\xi+\sqrt{1-|a|^2+(a\cdot\xi)^2}.
\]
Interpolate from $1$ to $r_a$ with fixed smooth cutoffs of the signed
coordinate, one on the smaller cap and zero outside the larger. The
resulting radial function $r$ is $\SO(k)$-invariant and $C^2$-close to
one. The squared gauge $|x|^2/r(x/|x|)^2$ has Hessian uniformly close
to $2I$ off zero by homogeneity and is $C^1$ at zero. Its sublevel is
convex by restriction to lines, and its level has positive curvature.
The different open spherical patches preclude a quadric by uniqueness
of the local quadratic equation.

On each smaller translated cap and a residual open patch of the centered
sphere, choose a still smaller patch with closure inside it. For each
fixed $N$ vary the initial mark there, the tangent direction in an open
set and the positive gap in a sufficiently short interval as in
\sref{sec:virtual}. Equation~\eqref{eq:gap} keeps all hits on the same
round patch, giving the required open $U_N$ and ordinary dense subset.
Thus for each scalar algebraic integral the rational coefficients of
\lref{lem:descend} are invariant under each \emph{whole} round billiard,
including the centered one. For a preserved union use its distinct-value
equation as in that lemma. For such a rational
coefficient $F$, write $W=x-(x\cdot v)v$ and set
\begin{equation}\label{eq:centers}
 B_a=|(x-a)\wedge v|^2=|W|^2-2W\cdot a+|a|^2-(v\cdot a)^2.
\end{equation}
Then $\{F,B_a\}=0$. In each central two-plane the map rotates a line
of fixed impact radius $\sqrt{B_a}$ by a generically irrational angle.
A rational function on a generic such circle invariant under this
rotation is constant, even with poles since the orbit of a regular value
gives infinitely many zeros of the difference. By the angular momentum
formula the Hamiltonian of $B_a$ rotates in just this plane about $a$.
The bracket identity follows by density.

Subtract the identities for opposite centers, and add them after
removing the zero-center term. This gives zero brackets with each
complementary $W_j,v_j^2$, hence with $v_j$. The $2(d-k)$ differentials
of these complementary $W_j,v_j$ are independent for $v_h\ne0$. Indeed the
mixed bracket block is up to sign $I-v_f v_f^T$, where $v_f$ is the
complementary velocity, and the velocities commute. For $k\ge2$ add
$B_0$. Its differential is independent by varying $W_h$ perpendicular
to $v_h$ at a generic point. All these Hamiltonian vectors annihilate
the momenta by rotation symmetry. The count
\[
              2(d-k)+1=2d-2-(2k-3)
\]
shows that they span the tangent space to a generic momentum fiber.
For $k=1$ the first $2(d-1)$ already span everything. Thus all such
coefficients and hence the algebraic integrals themselves are algebraic
over $\C(L)$, constant for $k=1$. Lemma~\ref{lem:minors} and the
block rank count prove exact maximal rank $k-1$ in all three classes.

\subsection{Analytic examples from a single reflection}\label{sec:exp}
The preceding examples use exact round patches. A different
construction gives real analytic examples and needs only one
collision. Write $x=(y,z)\in\R^k\times\R^q$, $q=d-k\ge1$, and put
\begin{equation}\label{eq:analytic}
 \begin{split}
 f(z)&=\sum_{j=1}^q e^{z_j}+e^{\sqrt2 z_1},\\
 \Omega_\epsilon&=\{\,|y|^2+|z|^2+\epsilon f(z)<1\,\},
                       \qquad 0<\epsilon<1/(q+1).
 \end{split}
\end{equation}
The function defining the sublevel has Hessian at least $2I$ and
the origin lies inside. Hence the boundary is compact, regular,
analytic and positively curved. We show that every scalar irreducible
algebraic function with the one-collision common-value property is
algebraic over $\C(L)$, interpreted as $\C$ when $k=1$.

The point and an unnormalized normal are
$(y,z)$ and $(y,b)$, where $b=z+\epsilon\nabla f(z)/2$.
The triples $(y,z,b)$ so obtained are Zariski dense in the full
affine space of these variables. First, the graph of $(f,\nabla f)$
is Zariski dense. The function $f$ and its partials are an invertible linear recombination
of the $q+1$ exponentials, and distinct monomials in those exponentials
have distinct exponent vectors. A polynomial relation would give
a sum of exponentials with polynomial coefficients on a generic
real line, with distinct real rates. Divide by the fastest exponential
and let the line parameter tend to infinity to exclude this.
The argument works on any real open set by analyticity.
Finally divide a proposed relation in $(y,z,b)$ by
$y_1^2+\sum_{i>1}y_i^2+|z|^2+\epsilon f-1$, treating $f$ as a
variable. Both signs of $y_1$ occur over an open set of the remaining
variables $y_2,\ldots,y_k,z$. The linear remainder vanishes by the
density just proved, since $b$ is free together with $z,f$.
Divisibility is impossible for a nonzero polynomial independent of
$f$. In particular the mirror lies on no quadric.

Use the single test $F$ in \eqref{eq:norm}, taking $R$ to be its
minimal polynomial with denominators cleared. At ordinary inputs
and outputs away from these denominators the identity is equivalent
to a match of two scalar branches. For unit incoming velocity $v$
at each actual mark it
extends from an open half-sphere to the whole velocity sphere after
clearing, first at generic marks and then by continuity. The density
of the triples makes the cleared identity valid for arbitrary $b$.
Thus at generic $x,v$ we may compare $v$ to \emph{any} generic unit
velocity $v'$ with $y\wedge v'_h=y\wedge v_h$. In fact
$v_h-v'_h$ is a multiple of $y$, generically nonzero, and the normal
can then be chosen proportional to $v-v'$. Reflection in this
normal takes $v$ to $v'$.

On an open box of such triples $(x,v,v')$ a fixed pair of branches
agrees, by the finite closed cover argument. Varying $v'$ alone
shows that the outgoing differential kills every vertical variation
$\delta v'$ with $\delta v'_h$ parallel to $y$. Projection of the
triples onto outgoing frames is a submersion at generic triples.
Indeed the component of $v_h$ orthogonal to $y$ is prescribed, leaving
a smoothly varying $q$-sphere of choices for $v$. Thus we have an
open set of outgoing frames. Rename the outgoing velocity $v$.
The same outgoing germ applies at $x+sv$ for all small $s$ since
it is a germ on line space. The variations there give vectors $(-s u,u)$ in transverse position and direction, where
\[
                   u\perp v,\qquad u_h\in\R(y+s v_h).
\]
For $k=1$ these span the entire line tangent space. For $k\ge2$
take $v_f\ne0$ in the complementary block and choose $e\cdot v_f=1$.
The constant choices $u=(0,w)$ with $w\perp v_f$ give $2(q-1)$
dimensions. Take also
\[
       u=(y+s v_h,-((y+s v_h)\cdot v_h)e).
\]
The three coefficients in $s$ of $(-su,u)$ are independent modulo
the preceding vectors, as their horizontal blocks show for independent
$y,v_h$. These $2q+1$ dimensions exhaust $\ker\dd L$ by the rank
count in \sref{sec:partial}. Hence $F$ is algebraic over $\C(L)$
by the differential criterion, first on this branch and thus in
its field. For a preserved union use the rational scalar coefficients
as before. The rotation chains give exactly the claimed ranks.

\subsection{The singular quartic}
Put $q=|x|^2$, $z=x_d$. The defining polynomial of \eqref{eq:quartic}
has Hessian
\[
              4(q+1)I+8xx^T+2e_de_d^T>0.
\]
Its real gradient vanishes only at zero, which lies inside the bounded
sublevel. For irreducibility over $\C$ put $a=x_1+ix_2$, $b=x_1-ix_2$.
As a quadratic in $a$ it would require $2-z^2$ to be a square in the
rational field of the other variables, impossible at its simple zeros.
The coefficients are primitive since the constant coefficient is not
divisible by $b$. No quadric contains a real open boundary patch since
taking a resultant in a transverse variable would give a common factor.
The homogenization is
\[
                 (q+w^2)^2+z^2 w^2-2w^4.
\]
It is not divisible by $w$, so affine irreducibility gives projective
irreducibility. All first derivatives vanish at $w=q=0$. The reduced
hypersurface itself is singular there. The horizontal rotation
block has $k=d-1$, so Proposition~\ref{prop:excess} gives the complete
polynomial algebra and \eqref{eq:chain} gives commuting rank $d-2$.
In particular, adjoining energy off the unit reduction would give
$d-1$ independent commuting functions on a nonellipsoid.

\subsection{Poles and algebraic branches at the equator}
It remains to treat a determination whose other conjugates need
not be preserved. Work on any convex $C^2$ nonellipsoid of revolution
as in \tref{thm:partial}. Translate the selected equator to height
zero. Write the meridian locally as radius
$R-\gamma z^2/2+o(z^2)$, with $\gamma\ge0$ and $R\gamma\ne1$.
For the quartic $R^2=\sqrt2-1$ and implicit differentiation gives
$R\gamma=1+1/(2\sqrt2)$.

Let $F$ be a scalar algebraic function whose conjugate values have
the common-value property at every generic finite iterate. We shall prove
\begin{equation}\label{eq:commC}
                            \{C,F\}=0.
\end{equation}
Use an oriented horizontal plane $V$ and positive signed area
$0<\ell<R$ in it as parameters, not yet fixed. At nonzero $L$ the line
lies in $V$ plus the axis,
and reflection preserves that space since the horizontal normal is
radial. Use the azimuth $\theta$ of the horizontal velocity, the height
$z$ at horizontal closest approach to the axis, and axial speed $u$ as
remaining coordinates. Indeed horizontal speed is $\sqrt{1-u^2}$ and
the signed impact radius is $\ell/\sqrt{1-u^2}$. At fixed $V,\ell$ the
Hamiltonian of $C$ is $\pm2\ell\partial_\theta$.

Put
$h=\sqrt{R^2-\ell^2}$ and $\alpha=2\arccos(\ell/R)$. To first order
in $(z,u)$, the collision height is $z+hu$, the normal's axial component
is $\gamma(z+hu)$, and the zeroth-order radial velocity is $h/R$.
The outgoing closest approach is horizontal distance $h$ beyond the
equatorial hit. Thus the angle advances by $\alpha+O(|(z,u)|)$ and the
normal linearization $T$ is
\begin{equation}\label{eq:waist}
      u'=u-\frac{2h\gamma}{R}(z+hu),\qquad z'=z+h(u+u').
\end{equation}
It has determinant one and trace $2-4h^2\gamma/R$. If $\gamma>0$, near
$\ell=R$ its distinct eigenvalues are $e^{\pm i\beta}$ with
\[
              \sin(\beta/2)=\sqrt{\gamma R}\sin(\alpha/2).
\]
In the elliptic interval sufficiently near $R$, outside a countable
exceptional set of $\ell$, there is no nontrivial integer relation among
$\alpha,\beta,2\pi$. An identity on a subinterval would extend to zero
angles and force $\beta=c\alpha$. The linear and cubic terms of the sine
equation give $c=\sqrt{\gamma R}$ and $c^3=c$, impossible. Each putative
relation therefore has only a discrete zero set in this interval.
If $\gamma=0$, choose just $\alpha/(2\pi)$ irrational. In that
case $T$ is a shear.

Suppose $G=\{C,F\}$ is nonzero. First work on the full open domain of
lines crossing the table, before restricting to a slice or to the
equator. For each fixed $N$ the billiard iterate $B^N$ is a $C^1$
diffeomorphism there because the two endpoints of an interior chord are
transverse, also at flat marks. On a box of simple sheets at both
ends, finitely many closed sets of matching pairs cover the box
by density. The union of their interiors is dense. On each such
interior differentiate the matching identity along the flow of
$C$, which commutes with $B^N$ by symplecticity and conservation.
Thus $G$ has a common value on a dense subset.
For a cleared scalar equation $R_G$ of $G$, form as in \eqref{eq:norm}
\[
         \prod_\sigma R_G\big(B^N L_0,G^\sigma(L_0)\big)=0 .
\]
Clear the norm denominators in the two line variables. The resulting
identity holds on the full domain by continuity
from the ordinary boxes. In particular it holds near the invariant
equator for this $N$, regardless of poles or ramification there.

Now choose a single slice $V,\ell$ with the stated nonresonance. Avoid
identical vanishing on it of only finitely many rational functions, namely
the denominators, leading coefficients and discriminants needed for the
fixed equations of $F,G$, and the field norms of the nonzero algebraic
elements used in forming them, in particular $G$. Such exclusions leave
an open dense parameter set since nonvanishing somewhere on a slice persists
nearby, and the slices over any parameter box sweep an open line set.
This choice does not have to work for every element of a function field.
Each $B^N$ preserves the slice and is locally invertible there, so the
fixed denominators remain generically nonzero also at the output.
For each $N$ restrict the cleared identity to this slice and only then
write $w=e^{i\theta}$ and dilate $(z,u)=tZ$.
In these algebraic coordinates every incoming branch of $G$ has a
nonzero Laurent--Puiseux initial $a(w,Z)$ by \sref{sec:rank}. It is
nonconstant in $w$ at generic $Z$. Indeed it is $\pm2\ell iw\partial_w$ of
the corresponding coefficient of $F$. Each such coefficient is algebraic
in $(w,Z)$ by successive subtraction of earlier terms in finite
algebraic extensions. An identity $w\partial_w f=\mathrm{const}\ne0$
would give an additive logarithm. Repeated continuation on a loop of
winding one about zero avoiding the finite branch set gives infinitely
many values, impossible for an algebraic function.

For this initial of order $v_0$, take the first nonzero coefficient of
a cleared output equation of $G$ at $(w',tZ',t^{v_0}Y)$. Call it
$H(w',Z',Y)$. It is Laurent polynomial in $w'$ and polynomial in $Z',Y$,
by the analytic horizontal speed root. At $Z'=Z$, $Y=a(w,Z)$ it is not
identically zero in $w'$ because a nonzero coefficient would otherwise make
$a$ algebraic over the field independent of $w$. Multiply the resulting
tests over all incoming branches. As in \eqref{eq:norm}, the
common-value identity forces the product to vanish at
\[
                    (w',Z')=(e^{iN\alpha}w,T^NZ),\qquad N\ge1.
\]
Indeed for fixed $N$ the scaled output differs from this pair by
$o(1)$ as $t\downarrow0$. Divide each factor by its own leading
power before taking the limit. This uses only first derivatives of
$B^N$ and gives an identity of the analytic incoming coefficients
by uniqueness from real parameters. No uniform neighborhood of the
iterates is required.

For $\gamma>0$, in an eigenbasis
of $T$, this is evaluation at the multipliers
$(e^{iN\alpha},e^{iN\beta})$ in a two-dimensional torus. Distinct
Laurent monomials give distinct geometric progressions, linearly
independent by the Vandermonde determinant. Thus the product vanishes
identically in both multipliers. Setting the second equal to one and
varying the first contradicts the nonvanishing at $Z'=Z$.
For $\gamma=0$ write $T^N=I+N(T-I)$. The product now gives a sum
of distinct exponentials $e^{imN\alpha}$ times polynomials in $N$.
These are independent over constant coefficients after grouping by
frequency. The shift minus one frequency kills its polynomial term
after enough applications and preserves the degree of every other
term. Thus each polynomial vanishes. Setting the shear parameter to
zero gives the same contradiction. This proves \eqref{eq:commC}.

If $F$ added an independent entry to $L$, the resulting rank would be
$2d-4$. Its bracket radical contains the nonzero differential of $C$
by \eqref{eq:commC}, so the even bracket rank would be at most $2d-6$,
contrary to \eqref{eq:rank}. The common-value argument applies jointly
since $L$ is single valued and conserved. Therefore $F$ is algebraic
over $\C(L)$. Together with
Corollary~\ref{cor:rational} this proves \tref{thm:partial}.
When $R\gamma=1$ the two angles coincide and the multiplier argument
does not separate them.

\section{Convex projective charts of space forms}\label{sec:curved}

We use curvature $\kappa=1$ or $-1$. A constant metric rescaling gives
the other nonzero curvatures. In dimension $d+1$ write $\ang{\cdot}{\cdot}$
for the form of matrix $\operatorname{diag}(I_d,\kappa)$. The model has
$\ang X X=\kappa$ with the positive last-coordinate choice in the chart.
Use
\begin{equation}\label{eq:metric}
 X=\frac{(p,1)}{\sqrt\sigma},\qquad \sigma=1+\kappa p^2>0,\qquad
 g=\sigma^{-1}I-\kappa\sigma^{-2}pp^T,\quad
 g^{-1}=\sigma(I+\kappa pp^T).
\end{equation}
These formulas follow by differentiation and multiplication. A unit
geodesic has ambient acceleration $-\kappa X$ by normality and the norm
identity. Thus geodesics project to straight lines. The constant unit
geodesic bivector $X\wedge\dot X$ determines the oriented geodesic because
its plane cuts out the geodesic and the bivector fixes the direction.
We use polynomial, rational or finite algebraic functions of these
bivectors, or smooth integrals algebraic in velocity as before. The
oriented geodesic chart and the two-intercept coordinates are algebraic
over one another by \eqref{eq:metric}. Locally the unit normalization
specifies the real branch. This also proves the flight reduction of
Proposition~\ref{prop:flight} in these charts.

\subsection{Contact and rank}
Reflection in a chart conormal $\nu$ is
\begin{equation}\label{eq:greflect}
           V\longmapsto V-2\nu(V)\frac{g^{-1}\nu}{\nu^Tg^{-1}\nu}.
\end{equation}
The second form of a graph is proportional to its Hessian. Indeed the
connection term on a velocity is parallel to it, since unparametrized
geodesics are straight, and hence has zero conormal component for
tangent vectors. On an open umbilic patch the ambient unit normal $N$
within the space form satisfies $\dd N=\mu\,\dd X$. Its derivative is
orthogonal to $X,N$. Mixed derivatives again make $\mu$ constant. If
elliptic, $N-\mu X$ is constant and its pairing with $X$ is the nonzero
constant $-\kappa\mu$. Squaring this affine-chart equation gives a
quadric with nonzero differential, since the original level is regular
and the constant is nonzero. This supplies the umbilic step of
\lref{lem:flex}. The other steps use fixed graph charts and apply
unchanged, starting with a containing Euclidean chart ball.

Move the real contact by an ambient isometry to the chart origin, a
local projective change preserving \eqref{eq:flex} with its transported
metric. In \eqref{eq:dilate}, $g^{-1}=I+O(t^2)$, and the components of
$g^{-1}\nu$ have orders $O(t^2),O(t),1+O(t^2)$. Equation~\eqref{eq:greflect}
therefore gives exactly \eqref{eq:reflect} to the stated orders. At any
mark it fixes tangents and reverses $\nu(V)$, which are the two facts
used in \eqref{eq:gap}.

For the transport argument let $V$ be a fixed affine direction, not
necessarily of unit metric length. The conserved normalization is
\[
 \Lambda^2=\sigma^2 V^T g V
    =(1+\kappa p^2)V^2-\kappa(p\cdot V)^2.
\]
The terms involving $s$ cancel under $p\mapsto p+sV$. At fixed $p$,
\eqref{eq:greflect} preserves $V^TgV$. Thus $\Lambda^2$, not generally
$V^TgV$ alone, is constant through flights and reflections before
direction rescaling. Differentiating $X$ in \eqref{eq:metric} gives
the unit geodesic bivector
\[
       X\wedge\dot X=\frac{(p,1)\wedge(V,0)}{\Lambda},\qquad
       \Lambda=\sigma\sqrt{V^TgV}.
\]
Carry one root through the chain, rescaling it with $V$ when a chart
component is normalized. At the origin $\Lambda^2=V^2$, so the same
sign continuation as in Proposition~\ref{prop:transport} applies.
The metric denominators and this length are units both in the gap
localizations and at the limiting normalized direction.
For slopes and intercepts no length factor is needed, so the proof of
Corollary~\ref{cor:growth} applies verbatim to the chart lines.

On a transverse section the primitive is
$(gV)\cdot\dd p/\sqrt{V^TgV}$ by differentiating the chart. On the
section $p$ has weight three and the slopes have weight two. There
$g=I+O(t^6)$ by \eqref{eq:metric}, so the weight-five term of the
two-form in \eqref{eq:form} is unchanged.
The Laurent expansion, independence argument and joint identity
\eqref{eq:norm} now give \eqref{eq:rank} on smooth nonquadric mirrors
under the chart hypotheses of \tref{thm:curved}. The tangent-value
argument applies to polynomials in the bivector, holomorphic in this
chart. A compact convex chart quadric is an affine ellipsoid by the
opposite-root test. No Euclidean transport theorem for polynomial
tensors in a curved metric has been used.

\subsection{Complete systems for chart quadrics}
Let the homogeneous equation be $\ang X{C X}=0$, negative inside,
where $C$ is self-adjoint for the ambient form. We may choose an
orthonormal ambient frame and positive scale so its ordinary quadratic
form is
\[
           \sum_{i=1}^d X_i^2/a_i-X_{d+1}^2,
           \qquad a_i>0.
\]
In the spherical case this is the spectral theorem and the signature
of the homogenized ellipsoid. In the hyperbolic case the form is
positive on all nonzero null vectors because the closed ellipsoid lies
strictly in the unit chart ball. On the upper unit hyperboloid it tends
to positive infinity at infinity by compactness of the normalized null
directions. Its negative minimum supplies a timelike eigenvector by
constrained differentiation. The orthogonal complement is positive
for both forms by signature. Diagonalize there. Positivity on null
vectors gives $a_i<1$ in this case. In particular the last eigenvalue
$-\kappa$ of $C^{-1}$ is distinct from all $a_i$.

For an ambient unit tangent $V$ let $U_t=(C^{-1}+tI)^{-1}$ and put
\begin{equation}\label{eq:curvedint}
    F_t=\ang X{U_tV}^2-\ang X{U_tX}\ang V{U_tV}.
\end{equation}
These are polynomials in $X\wedge V$, by expansion of a two-by-two
determinant. At the hit the vector $CX$ is tangent to the space form
and normal to the mirror. Using $U_tC=(C-U_t)/t$ and $\ang X{CX}=0$
shows that it is an eigenvector of the quadratic form in $V$ in
\eqref{eq:curvedint}, with eigenvalue $-\ang X{U_tX}/t$ for $t\ne0$.
Hence all reflections preserve $F_t$. The ambient bracket calculation
of \sref{sec:systems} holds with ambient pairings and $1-a_t$ replaced
by $-a_t$ because the same antisymmetrized expression vanishes. These brackets
restrict to the unit tangent constraints. Indeed the determinant is
invariant under adding a multiple of either vector to the other and
under reciprocal scalings. These are the Hamiltonian flows of the three
pairings $\ang X X/2,\ang V V/2,\ang X V$ up to sign, so the ambient
fields are tangent to all constraints and project modulo geodesic flow.

Take $r-1$ simple-pole coefficients at the distinct spatial poles and
the rotation chains of equal spatial blocks, as in \sref{sec:systems},
using $X_iV_j-X_jV_i$. At $X=e_{d+1}$ the velocity is spatial, so
$\ang X{U_t V}=0$ and $\ang X{U_t X}=\kappa/(t-\kappa)$. Index the
distinct spatial eigenvalues by $i$ and let $p_i$ be the sum of squared
speeds in the entire $i$th block. Then \eqref{eq:curvedint} gives
\[
 F_t=-\frac{\kappa}{t-\kappa}\sum_{i=1}^r\frac{p_i}{t+a_i},\qquad
 \operatorname*{Res}_{t=-a_i} F_t=\frac{\kappa p_i}{a_i+\kappa}.
\]
The last pole is distinct, so any $r-1$ of these nonzero multiples of
the block speeds squared have rank $r-1$ under $\sum p_i=1$.
Keep $V$ spatial along the first block
directions, take small spatial $X$ in the other directions, and adjust
$X_{d+1}$ by the norm equation. The tangency constraint holds, the
prefix sums are again triangular in the position squares, and the
residues vary smoothly in these squares. This gives rank $d-1$.

\subsection{Sight cones in a space form}\label{sec:ambient}

Let $S$ be the boundary of a convex body in the chart and suppose
the support test holds on a dense set of marks. Write $N$ for a
chosen outward supporting unit normal in the space form at $X$ and
$E=\{X,N\}^\perp$. For a point $Y$ over $K$ put
\begin{equation}\label{eq:ambdepth}
 t=-\ang N Y>0,\qquad Y=cX+t(w-N),\qquad
 c=\kappa\ang X Y,\quad w\in E.
\end{equation}
Chart separation gives the sign and a uniform positive depth bound
by compactness. Perspective is a quotient of affine functions with
positive denominator and the segment points along $w-N$ at $X$
(spherical distances in the chart are below $\pi$). Thus
\eqref{eq:sym} holds at the tested marks and passes to limits of
their normals.

In fact these limits specify a unique continuous supporting normal
on $S$. In the positive tangent space $X^\perp$ consider the solid
cone of rays to $K$, truncated by the metric unit ball. Any limiting
normal must point opposite its relative centroid, by symmetry and
strict separation. This argument uses the cone \emph{at the limit}
and requires no continuity of volume when the span drops dimension.
Compactness and uniqueness give continuity. Passing to chart
conormals now gives a $C^1$ boundary by the supporting inequalities
of \sref{sec:support}.

Write $H=\operatorname{aff}K$ in the chart. On $S$ if $\dim H=d$,
and on $S\setminus H$ otherwise, the boundary is locally $C^{1,1}$.
Indeed in local orthonormal frames the truncated cone is parametrized
by the metric unit directions to $Y$ times $[0,1]$. These directions
are smooth in $(X,Y)$ on separated compact sets. The spans are the
images under the chart differential of the Euclidean sight spans,
so admit smooth local frames on this working set. The inball and
first-moment estimates of \sref{sec:support} apply unchanged.

At a differentiability point of $N$ the operator $A=\dd N|_E$ maps
$E$ into itself and is symmetric positive semidefinite. This follows
from the chart graph Hessian as for \eqref{eq:greflect}. Parallel
transport to first order in the mirror along $u\in E$ gives the
ambient derivative $-N\ang a{Au}-\kappa X\ang a u$ for $a\in E$.
Differentiating $\ang a Y/t$ at a fixed maximizer gives
\begin{equation}\label{eq:ambder}
                 \ang{a+hw}{Au}-(c/t)\ang a u .
\end{equation}
On the sphere $c$ can have either sign. The Euclidean argument
excluding a flat direction by comparing depths therefore fails.
The following weaker alternative suffices.

\begin{lemma}\label{lem:dich}
At every such point either $A=0$, or $A>0$ and the perspective is
an ellipsoid, possibly degenerate.
\end{lemma}
\begin{proof}
For $u\perp a$ the depth term disappears. As in \eqref{eq:faces}
the right derivative of $|a|^2+h(a)^2$ in the direction $Au$ is
nonnegative. If $0<\rank A<n$, take $a$ outside $\operatorname{im}A$.
Every $b\in\operatorname{im}A$ is $Au$ with $u\perp a$, by adjusting
a preimage in the kernel. This remains true along $a+\R b$.
Both directions of this line give nonnegative right derivatives,
so the function is constant there. This contradicts the term
$|a|^2$ for $b\ne0$. For positive definite $A$ the connected-level
argument giving \eqref{eq:perspell} applies.
\end{proof}

The set of points with $A>0$ has positive measure. Otherwise $N$ is
constant on each connected component of the working set, by local
Lipschitz regularity and integration on coordinate lines. The working
set is dense and connected or consists of two pieces with intersecting
closures, by radial projection as in \sref{sec:support}. Continuity
would give a single supporting hyperplane for the entire boundary.

\subsection{The support pencil and flat pieces}\label{sec:flat}

For a self-adjoint ambient operator $D$, use $\ang p{Dp}$ as a
quadratic form on hyperplane normals, identifying vectors and
covectors by the ambient pairing. A chart ellipsoid of center $b$
and shape $F\ge0$ has dual support equation
\begin{equation}\label{eq:dual}
                    l^T F l-(l\cdot b+r)^2=0
\end{equation}
in the coordinates of a plane $l\cdot y+r=0$. Its form is negative
on strictly separating planes. The following argument recovers the
outer equation even when the inner form is known only through
sections on a measurable set of marks.

At any mark where the restriction of $\ang p{Dp}$ to $X^\perp$
describes the support planes through $X$, with $\ang N{DN}<0$,
one has
\begin{equation}\label{eq:ambnormal}
       DN=\alpha N+\beta X,\qquad \alpha=\ang N{DN}<0 .
\end{equation}
Indeed for $p=a+sN$ the two support roots are $h(a)$ and $-h(-a)$.
They are opposite, so the mixed term vanishes. If the roots
coincide, the quadratic in $s$ has only one distinct real zero
and the same conclusion holds. Conversely, for the actual form
\eqref{eq:dual}, \eqref{eq:ambnormal} gives the support symmetry.

Suppose on a connected open part of the working set one fixed $D$
has this property at almost every point with $A>0$, a set of positive
measure there. The locally Lipschitz function $\alpha=\ang N{DN}$
is constant. Its differential $2\ang{\dd N}{DN}$ vanishes at these
points and also wherever $A=0$. We claim that $D-\alpha I$ is
invertible. Otherwise, wherever $\beta\ne0$ in \eqref{eq:ambnormal},
$X$ lies in a fixed proper linear space. This cannot happen on a
positive-measure subset with $A>0$. At a density point the space
would contain $X$ and its tangent space by differentiation, hence
be exactly their span. The corresponding tangent hyperplane has
isolated contact by the definite quadratic term of the chart graph.
Here and below, a differentiable identity valid on a set of density
one can be differentiated at that point, by approaching in cones
about each direction. If instead $\beta=0$ almost everywhere on
the indicated set, differentiate $(D-\alpha I)N=0$ at such a density
point. Its kernel contains $N$ and $A(E)=E$, hence all of $X^\perp$.
The negative definite restriction would admit no nonzero null covector. This proves the claim.

It follows that at all the marks in question
\begin{equation}\label{eq:ambientpencil}
 \ang X{(D-\alpha I)^{-1}X}=0,\qquad
                N\ \text{is parallel to }(D-\alpha I)^{-1}X .
\end{equation}
If $\dim H<d$, take one positive definite mark in the working set.
The one-view argument of \sref{sec:glue} already gives a chart
ellipsoid in $H$, including the point case. Use its actual form
\eqref{eq:dual} at \emph{every} mark. Constancy of $\alpha$ on the
working components and continuity across $H$ give one parameter.
Invertibility follows on a component with a positive-measure set
of definite points, so \eqref{eq:ambientpencil} holds everywhere.

Now suppose $K$ is full dimensional. At each mark with $A>0$ the
view is an ellipsoid with interior. Its support equation on $X^\perp$
is $s^2=\ang a{G_Xa}$ with $G_X>0$. An ambient normal $p$ represents
the affine plane with coefficients $(l,r)=(p_{\rm spatial},\kappa p_{d+1})$
in \eqref{eq:dual}. Thus $X^\perp$ is precisely the projective
section of planes through the chart mark. Translating the affine
origin into $\operatorname{int}K$ preserves the pair and triple
incidences used in \lref{lem:glue}.

We first obtain a fixed $D$ locally. Choose a density point $X_0$ of the definite marks which
is itself definite. Use three reference marks as in \lref{lem:glue},
chosen among the definite marks. In a tangent chart take three small
simultaneously scaled balls about the reference vectors, with radii
a small fixed fraction of the scale. Density gives a definite mark
in each ball, and all the noncollinearity and separation conditions
persist. The proof of \lref{lem:glue} with these three references
extends the section equations to one form agreeing at \emph{all}
definite marks near $X_0$. No sections at other marks are used.
Choose the negative normal sign at $X_0$ and shrink by continuity.
The preceding argument gives \eqref{eq:ambientpencil} at those
definite marks, with one constant $\alpha$.

\begin{lemma}\label{lem:flat}
In a neighborhood of $X_0$ the whole mirror lies on this quadric.
\end{lemma}
\begin{proof}
Normalize $(D-\alpha I)^{-1}X$ to positive unit square with the
sign giving $N$ at $X_0$. This defines a smooth ambient function
$N_*(X)$ locally. It agrees with $N$ at the definite marks nearby.
At $X_0$ its derivative along $S$ is that of $N$, by density, so
has rank $n$. Choose a linear projection $P$ to $\R^n$ such that
$y=PN_*(X)$ gives $C^1$ coordinates on $S$ there. In a small box
the Lipschitz map $y\mapsto PN(X(y))$ has derivative either $I$
or $0$ almost everywhere. Indeed it agrees with $y$ at the definite
marks, hence has derivative $I$ at almost every such mark by the
density theorem. The other derivative is zero by \lref{lem:dich}.

Each component depends only on its own coordinate by integration
along lines and continuity. Its one-variable derivative agrees
almost everywhere on the box with that of any other component.
Since $n\ge2$, Fubini's theorem makes the common derivative constant.
It is one on a set of positive measure, hence one almost everywhere.
The definite marks are therefore dense and the equation extends to
the whole box.
\end{proof}

To see that the equation propagates, let $U$ be the connected open
patch so obtained, extended maximally with the same quadric and section
identities. The latter hold on the first box by density and
continuity of the views. Its second form is everywhere definite by the nonsingular cone
argument of \lref{lem:flex}. If $U$ has a boundary in $S$, choose
a coordinate ball inside $U$ touching that boundary at $X_1$, by
taking the distance from a nearby interior point to the complement
in a chart. Take three references inside this ball approaching
$X_1$ in three fixed inward directions, with the four limiting
scaled points in general position in a two-plane. As before they
give the section equation at all definite marks near $X_1$.
The form is the same $D$ up to scale by uniqueness from the
three reference restrictions.
The sign at $X_1$ follows from $\ang N{DN}=\alpha<0$ by continuity,
and the constant is unchanged by overlap. The rank of $\dd N_*$
along $S$ at $X_1$ is still $n$, since the tangent plane agrees
with that of the nonsingular quadric there. The box argument of
\lref{lem:flat} applies with this rank and the positive measure of
the ball on the known side. Thus the definite marks are dense in
the new box. Both identities extend by continuity, contradicting
maximality. This proves \eqref{eq:ambientpencil} on $S$.

The global dual-section argument of \sref{sec:glue} now recovers
the full-dimensional $K$. Its actual form \eqref{eq:dual} equals
the reconstructed form up to positive scale. In all cases the
mirror is the entire compact quadric boundary by local openness
and compactness. If the inner equation is $\ang Y{C_0Y}=0$ with
interior negative, one may take $D=C_0^{-1}$ by projective duality.
Equation~\eqref{eq:ambientpencil} for the actual dual form and
$\alpha<0$ specifies the confocal pencil, also for a degenerate
inner body. Conversely for such a nested pair the normal is
proportional to $(D-\alpha I)^{-1}X$, giving \eqref{eq:ambnormal}
and hence the support condition.

\begin{corollary}\label{cor:commute}
Let $K\subset\operatorname{int} B$ be compact convex bodies with
interior in any of the three charts. On oriented geodesics use the
last-hit reflection $T$ at regular transverse exits, acting as the
identity on lines missing the body. Suppose the lines on which both
compositions are defined and $T_K T_B=T_B T_K$ are dense among
all lines meeting $\operatorname{int}K$.
Then the bodies are chart ellipsoids confocal in the metric of
the corresponding space form.
\end{corollary}
\begin{proof}
We adapt Glutsyuk's fixed-set argument~\cite[Proposition~3.1]{Glutsyuk20}.
The outer map is injective on its transverse domain since the first
hit of the outgoing line recovers the reflection point and hence
the incoming direction. If $T_B L$ missed $K$ at a tested line,
commutation would give $T_B T_K L=T_B L$, although $T_K L\ne L$.
Both inputs cut the outer interior, which is a contradiction.
Now orient any support line of $K$ through a regular outer mark
towards that exit. Approximate it by tested lines. The exit is
transverse, and the approximating normals converge to the unique
normal there by the supporting inequalities. The limiting reflected
line meets $K$ by compactness. This is the support condition, so
Theorems~\ref{thm:caustic} and~\ref{thm:curved} apply.
\end{proof}

\subsection{The hemisphere outside the chart hypothesis}
For the whole open hemisphere let $R$ flip the last ambient coordinate.
From an equatorial point $P$ with inward unit velocity $V$, the first
leg $P\cos s+V\sin s$ reaches $(-P,-V)$ at $s=\pi$. The next starts
at $(-P,-RV)$ and ends at $(P,RV)$, restoring $V$ on reflection. Thus
the square of the map is the identity on the regular section. The
closure is not contained in an open hemisphere. This example does not
classify billiards outside the chart hypothesis.

\subsection{Periodic states for analytic chart mirrors}
In a compact convex chart \eqref{eq:gap} gives a nonzero first-order
displacement for every fixed positive iterate at short chords of an
elliptic patch.

For a Euclidean or space-form convex chart with real analytic
mirror this implies that the periodic set has measure
zero. No boundary segment is possible because the line would continue locally
in the analytic mirror and then by closedness and analytic uniqueness
along the entire affine line, contradicting compactness. All distinct
ordered pairs of marks are thus transverse. Their space is connected
by radial projection and moving one endpoint at a time. Every iterate
is analytic there and not identically the identity by the short-chord
displacement. Locally some scalar coordinate of its displacement is not
identically zero. At each zero of such a scalar, a derivative of least
positive order is nonzero, so the point lies on the regular zero set of
a derivative one order lower. Countably many such hypersurfaces in a
countable atlas and a countable union over periods suffice. This argument
does not give a periodic-set theorem for general smooth tables.

\section{Twice differentiable mirrors}\label{sec:regularity}

The transport proof uses derivatives of arbitrarily high order, but
only on an open elliptic patch. We now explain why the reflection
identities supply enough such patches on a $C^2$ mirror. The difficulty
is then to join them. A dense union of smooth pieces by itself gives
no control of third derivatives on their complement.

\begin{proposition}\label{prop:join}
Let $U$ be a connected open elliptic part of a $C^2$ mirror in any
of the three charts. Suppose that an independent finite algebraic
tuple with $k-s=n$ has common joint values on dense sets of the short
chains of every length in $U$, including length one. Then $U$ lies
on one nonsingular projective quadric. The same conclusion holds if
a nonconstant polynomial integral has one value on all the tangents
of $U$.
\end{proposition}

We adapt the pencil and second-order contact arguments of
Peng and Wu~\cite{PWrat} for rational integrals. Two points need
care for a finite tuple. A matched pair at a transverse collision
can belong to different sheets. At a generic tangency of a
\emph{moving} family of quadrics, however, the two sheets must agree.
We use the first observation to recover regularity and the second to
restrict the possible families of quadrics.

\subsection{Smooth patches are dense}

On each ordinary branch of full rank the complex kernel is isotropic.
We first show that on an open dense set of real unit frames $(x,v)$
the velocity differential of the branch at fixed $x$ is injective
\emph{on real vectors}. Consider one real geodesic along which the
branch is regular. Identify variations of this geodesic by their
transverse position and transverse velocity $(a,b)$ in a parallel
orthonormal frame at time zero. The symplectic pairing is
$b\cdot a'-b'\cdot a$, by the line primitive in normal coordinates.
Variations fixing the point at time $t$ satisfy
\[
             a=-\rho(t)b,\qquad
       \rho(t)=t,\ \tan t,\ \tanh t
\]
in the Euclidean, spherical and hyperbolic cases, respectively, for
small $t$. Indeed the transverse variation $j$ solves
$j''+\kappa j=0$ with $j(0)=a$ and $j'(0)=b$, as follows also by
differentiating the ambient geodesic formula. For two distinct small times the
corresponding nonzero real $b$'s in the kernel would be orthogonal
by isotropy. At most $n$ times can therefore be exceptional.
Applying this to the finitely many sheets proves the assertion.
The real restriction matters for complex-valued integrals.

In any open patch of $U$ take a small box of transverse marked data
with ordinary input and output, full rank and locally labeled branches.
Both line projections are local diffeomorphisms there. By continuity
and the finite closed cover by matching pairs, one pair agrees
throughout a smaller box. If the outgoing branch has injective real
velocity differential somewhere in it, freeze the incoming direction
in a local analytic unit frame. Select $n$ real or imaginary components
with invertible outgoing velocity derivative. The implicit function
theorem then gives the reflected direction as an analytic function of
the base point in an ambient neighborhood, agreeing on the mirror.
The difference of the directions gives its normal line. In a graph
chart the first derivatives are consequently smooth functions of the
point and graph height. Repeated differentiation gives smoothness.

Otherwise the outgoing branch has deficient vertical rank on this
whole box. In algebraic coordinates for the base and the unit
direction, a real minor nonzero as an ambient germ exists by the
preceding time argument. It is algebraic, since complex conjugates on
real arguments and derivatives of algebraic germs are algebraic.
The nonzero constant term of a cleared minimal equation for this minor
vanishes on the outgoing box. That box contains an open set of
directions over each mark in a subpatch. Equating coefficients in
the direction coordinates puts the subpatch on the zero set of a
nonzero polynomial in the base alone. A polynomial of least degree
vanishing there has nonzero gradient somewhere on it. The implicit
function theorem gives a smooth subpatch again.

In the prescribed-value case subtract the value. The resulting
polynomial on geodesics cannot vanish on entire pencils over an
open mirror patch, since transverse lines fill an open set. Work
where the velocity restriction is nonzero. In local graph
coordinates write direction vectors as $(u,r)$, normalized to unit
length, with tangency at $r=\dd f(u)$. For an open set of $u$ the
vanishing order in $r$ is finite. Choose the least such order $j$
over the patch and directions. It persists in a product neighborhood
by continuity and minimality. The $(j-1)$st derivative in $r$ now
determines the tangent slope by the implicit function theorem (take a
real or imaginary part with nonzero derivative). Use $n$ independent
$u$'s there to recover $\dd f$ and bootstrap as above.

The local smooth obstruction of Sections~\ref{sec:rank}
and~\ref{sec:curved} thus puts a dense open part of $U$ on quadric
patches. Their homogeneous matrices are invertible by ellipticity.

\subsection{The possible quadratic forms}

Use homogeneous columns $P$ and symmetric matrices $Q$ for the
quadrics, writing $Q(P,V)=P^TQV$. On covectors let $G$ be
$\operatorname{diag}(I_d,0)$ in Euclidean space and
$\operatorname{diag}(I_d,\kappa)$ otherwise. At a physical point
$P$ of the quadric,
\[
                 (QP)^TG(QP)>0 .
\]
Indeed in a centered chart at the point, with $P$ the last unit
column, this is the squared length of the spatial conormal.
We claim that the inverse matrices of the patches, up to scalar,
lie in finitely many pencils
\begin{equation}\label{eq:dualpen}
                         B+tG .
\end{equation}
A single member is allowed.

Here are details on the parameter set. Take the complex Zariski
closure of the actual projective matrices. Every irreducible
component contains a Zariski dense set of the actual matrices off
the other components, so it is real and has smooth real points
with a physical elliptic patch. On the invertible locus the cleared
one-collision identity persists. Indeed for the two lines $L,L'$
take the product over \emph{pairs} of sheets of
\[
                \sum_i q_i(F_i^\sigma(L)-F_i^\tau(L')) ,
\]
with independent indeterminates $q_i$. Its coefficients are rational
in the two lines by conjugation. Clear denominators separately in the
two inputs, using the monic equations or the symmetric product.
At ordinary inputs vanishing as a polynomial in $q$ is equivalent
to a joint match. Substitute reflection with conormal $QP$.
To see the algebraic conditions explicitly, represent a direction
by an arbitrary affine vector and normalize it with one square
root as in \sref{sec:curved} (ordinary length in Euclidean space).
Both signs are available since an identity on an open unit pencil
extends to the whole sphere after clearing. Separate the two signs
and clear the metric and normal denominators. Each coefficient
in the direction variables must vanish on $Q(P,P)=0$, hence be
divisible by that irreducible quadratic. An open real patch suffices
by local complexification. This divisibility is closed in $[Q]$ since
after homogenizing, multiplication by $Q$ on forms of the required
degree has constant rank, so membership in its image is a minors
condition. Conversely, on any nearby real quadric patch transverse
rays at each end sweep open sets, so the original denominators can
be removed on a dense open set. In the prescribed-value case use
the same argument with a tangent direction, eliminating one component
by $Q(P,V)=0$ on a chart where that coefficient is nonzero.

Consider a regular real analytic arc $[Q(t)]$ in the smooth locus
near such a matrix, so $\dot Q$ is nowhere proportional to $Q$.
Near a mark with $\dot Q(P,P)\ne0$ the quadrics foliate a neighborhood.
Such marks exist by irreducibility. The map sending the leaf, a mark
on it and a unit tangent direction to the corresponding geodesic is a
local diffeomorphism. A variation fixing the geodesic moves the mark
along it, hence does not change the leaf to first order. Tangency
then excludes motion along the line by the definite second form.
Dimensions agree. This already precludes any such path in the
prescribed-value case, since it would make the polynomial constant
on an open set.

For the tuple let $\lambda(L)$ be the local leaf label of the
tangency. Discard duplicate components. Choose a central flag where
all joint values are distinct and ordinary and all branches have
full rank. Here we vary the leaf as well as the mark and direction,
so these flags form a dense open set by the local diffeomorphism.
Near this line a match at reflection must use the same branch at both
ends, since reflection fixes the central tangent line. In a connected
analytic box of marks, leaf labels and directions near the flag,
one branch $F$ therefore satisfies the reflection identity throughout because
the finite union of proper analytic zero sets has empty interior.

At each nearby tangent ray the variation of direction along the
mirror normal at fixed mark is killed by $\dd F$, by differentiating
reflection. This vector spans the characteristic of the hypersurface
of rays tangent to the leaf. Indeed its symplectic pairing tests the
normal part of the variation of the mark, which vanishes on that
hypersurface. Isotropy now gives $\ker\dd F\subset\ker\dd\lambda$.
Complexify the real analytic label and the identity locally. In
holomorphic submersion coordinates for $F$ it follows that $\lambda$
is locally a function of $F$. Thus reflection at the central mark
preserves tangency to nearby leaves for all lines in this box.

This has a short expression in discriminants. Use centered coordinates
at $P$ with unit normal $N$ and horizontal tangent vector $V$, both
lifted with last coordinate zero. For a neighboring matrix $Q_t$,
tangency of $V+rN$ is the quadratic equation
\[
 Q_t(P,V+rN)^2-Q_t(P,P)Q_t(V+rN,V+rN)=0 .
\]
On one side of the central leaf the two slopes are real, distinct
and small. Indeed the leading coefficient tends to $Q(P,N)^2>0$
and the constant term has nonzero first derivative
$-\dot Q(P,P)Q(V,V)$. Both contacts tend to $P$. Reflection exchanges
the slopes, so the linear coefficient vanishes. Differentiating it
at the central leaf gives
\begin{equation}\label{eq:pencilvariation}
       \dot Q(P,V)Q(P,N)=\dot Q(P,P)Q(V,N).
\end{equation}
This holds for all tangent $V$ by linearity and at every moving mark
on the arc by density of the chosen flags and continuity. Since $GQP=Q(P,N)N$ in these coordinates,
\eqref{eq:pencilvariation} says that
$\dot Q(P,P)/\big((QP)^TG(QP)\big)$ has zero derivative along the
quadric.
Consequently, for scalars $a,b$,
\[
                  \dot Q=aQGQ+bQ,\qquad
           \frac{\dd}{\dd t}Q^{-1}=-aG-bQ^{-1}.
\]
Indeed a quadratic vanishing on the patch is proportional to $Q$.
The two matrices on the right are independent since $(QP)^TG(QP)>0$
there. Their coefficients are thus locally analytic. The differential
equation gives \eqref{eq:dualpen} along the path. All paths through
the same matrix give the same projective line. A real open ball in
the smooth locus is Zariski dense in its irreducible component, by
analytic coordinates. Applying the argument there, and counting
zero-dimensional components separately, proves the finiteness claim.

\subsection{A change of pencil is impossible}

Fix a patch matrix $Q$ and let $U_Q$ be the relative interior of
its zero locus in $U$. At limits of $U_Q$ the mirror agrees with
$Q$ through order two. For each pencil take the relative closure
in $U$ of its patches. These finitely many closed sets cover $U$.
On the set for $B+tG$ the function of the mirror's tangent covector
$\nu$ given by
\[
                    t_B(\nu)=-\frac{\nu^TB\nu}{\nu^TG\nu}
\]
has zero differential along the mirror, by continuity from the
patches where it is their constant parameter. This uses $C^2$
regularity. At a boundary point of $U_Q$ some different pencil
must occur. Otherwise in a connected neighborhood the one parameter
has zero differential everywhere and equals the parameter of $Q$,
putting the whole neighborhood on $Q$ by density.

For each different pencil the incident point is critical for
$t_B(QP)$ on $Q(P,P)=0$, since the Gauss maps agree to first order.
There are only finitely many critical values. Indeed on the open
complex quadric where the denominator is nonzero the differential
vanishes on each irreducible component of the critical locus, hence
the function there is constant by separability. At each such value
the projective matrices of approaching patches have a unique limit
$D$. Use the adjugate of $B+tG$ after canceling its common vanishing
power at that value. If $B+tG$ becomes singular, the limiting image
lies in its proper kernel by the inverse identity. Otherwise $D$ is
the inverse up to scale. In either case $D$ is not proportional to
$Q$. Passing to the limit on the patches, $D$ vanishes through
order two on the mirror and hence on $Q$ at the incident point.

For each fixed $D$ only finitely many such points exist. First-order
contact gives $DP=cQP$. Differentiating twice on the cone gives
$(D-cQ)|_{\ker (QP)^T}=0$. Thus the nonzero quadratic $D-cQ$ has
the linear factor $(QP)^T$, and has rank at most two. A three-row,
three-column minor with nonzero leading coefficient in $c$ gives
finitely many $c$'s. Each leaves at most two linear factors, and $Q$
is invertible. This proves finiteness of the boundary of $U_Q$ in
$U$. A connected manifold of dimension $n\ge2$ stays connected upon
removal of finitely many points. Hence $U_Q$ is dense in $U$ and $Q$
vanishes throughout. This proves Proposition~\ref{prop:join}.

Apply the proposition on a connected component of the elliptic
locus, using \sref{sec:virtual} on the smooth subpatches. The
one-collision comparisons used to find those subpatches hold already
for $C^2$ mirrors by transverse projection and the flight identities.
The closedness argument of \lref{lem:flex} now makes the entire
boundary component an ellipsoid in its chart. This completes the
regularity step in Theorems~\ref{thm:main}, \ref{thm:shell}
and~\ref{thm:curved}.

\section{Invariant tangencies without a chosen contact}\label{sec:immersed}

We prove the remaining assertions of Theorems~\ref{thm:caustic}
and~\ref{thm:curved}. The table is convex, the hypersurface
source is compact without boundary, and its image
lies in the interior. No convexity of this image is assumed. In the
curved case all convex hulls and affine dimensions are taken in the
projective chart.

\subsection{What the hull determines}
Take the convex hull of the image. It is compact since an affine dependence
reduces a convex combination until at most $d+1$ terms remain, giving
a compact simplex parametrization. It is full dimensional since an
equal-dimensional immersion into an affine hyperplane would be open
and have compact image. By the positive depth weights, every perspective
maximum at a regular mark is attained already on the image.
The supporting plane there is
tangent, so its line from the mark reflects to a line meeting the image.
Thus \eqref{eq:sym} holds at all regular marks, a dense set.
Gruber's theorem~\cite{Gruber} in Euclidean
space, or \sref{sec:ambient} in the curved case, gives a confocal pair
consisting of the hull and the table. Every boundary point of the hull
is exposed and hence belongs to the image. In particular the
mirror is now smooth and strictly convex, so every hit is tested.

For an embedded $C^1$ hypersurface the hull boundary is open in it by
equal-dimensional local graphs, and closed by compactness. It is one
component. All tangent lines of the other components enter the hull
interior. Their reflections cannot be tangent to its boundary since reflection
is an involution preserving the boundary of the perspective set. The
remaining components therefore still have invariant tangencies. Iterate
over the finitely many components. This proves the embedded assertion.
For an immersion, inclusion of the hull boundary need not eliminate
additional sheets, and this removal argument is not justified.

\subsection{Recovering a regular outgoing contact}
Consider a $C^2$ immersion. At a contact with nonsingular second form,
choose a nonasymptotic tangent direction, that is, one on which that
form does not vanish. The tangent-line map from the unit tangent bundle
has rank $2d-3$ there. Indeed use affine line coordinates. A kernel
variation must keep the direction fixed and move the contact along the
line. Differentiating the tangent constraint excludes exactly this
motion in a nonasymptotic direction. The mirror hit is transverse by
strict interior containment and convexity. Its reflection is a local
diffeomorphism, so the reflected regular patch is again a hypersurface
in line space.

On a dense open subset of such a patch a $C^1$ outgoing contact can be
chosen locally. To see this, exhaust the regular part of the outgoing
tangent-line map by countably many compact pieces in embedding charts.
Its critical image has zero $(2d-3)$-dimensional measure. Indeed for a
$C^1$ map from dimension $l$, subdivide a compact chart box into cubes
of side $r$. In a cube containing a deficient point the image lies
within $o(r)$ of an $O(r)$ piece of an $(l-1)$-plane, uniformly by
continuity of the derivative. For small $r$ cover it by
$O(\epsilon^{1-l})$ balls of radius $O(\epsilon r)$. Summing over
$O(r^{-l})$ cubes gives $l$-dimensional content $O(\epsilon)$, proving
the claim. The critical image is a countable union of compact null
sets by exhaustion. Baire's theorem on every relatively open subpatch
now gives a dense union of relative interiors of the regular compact
images. Use the inverse embedding on those interiors. This proves the
matching assertion without a prior rank assumption on the outgoing
data. Only now do we have a fixed outgoing germ on open families, as
in the local problems of Berger~\cite{Berger} and
Glutsyuk~\cite[Theorem~1.10]{Glutsyuk20}. We derive the local equation
directly to track its parameter across the unmatched set.

\subsection{A local equation for the two contacts}
In Euclidean notation parametrize a local incoming sheet with nonsingular
second form by its normal $p$, allowing positive scaling. Write the
contact as $y(p)$ and $H(p)=p\cdot y(p)$, so $\dd H=y\cdot\dd p$.
At the mirror $x$ let $p=a+sN$, $a\in E$. Solve $p\cdot x=H(p)$ for
$s=s(x,a)$ since the derivative in $s$ of the difference is the positive
depth $t=N\cdot(x-y)$. In \eqref{eq:persp} we have
\begin{equation}\label{eq:slope}
                   s=a\cdot w,\qquad \dd_a s=w\cdot\dd a.
\end{equation}
In the curved case parametrize by ambient normals $p$ of tangent
projective planes. Locally these are covectors $(l,-H(l))$ in the
affine graph description, with $H$ the chart support germ just defined.
Thus they form a regular cone with tangent equation $\ang{\dd p}Y=0$.
For $p=a+sN\in X^\perp$ this solves for $s$ by
$\ang N Y=-t\ne0$, giving \eqref{eq:slope} with the positive metric
on $E$ and \eqref{eq:ambdepth}. In either notation these data parametrize
an open set of incidences. A contact and a line give a transverse hit,
and conversely the plane through that hit gives its local contact and
the line joining them.

At fixed hit the image of $\dd w$ is $a^\perp$ in $E$. First,
$a\cdot\dd w=0$ by \eqref{eq:slope}. If $\dd w=0$, the contact moves
along the fixed ray. The kernel test for the tangent-line map forces
zero contact motion by nonasymptoticity, leaving only radial scaling of
the normal. This proves the rank assertion. The chosen outgoing contact
has slope $-w$ and positive depth $t'$. Its normal kills the ray and
all variations of that contact at fixed hit. Its horizontal part thus
kills $\dd w$ and cannot vanish, since it must annihilate the ray. After
scaling, possibly with a change of sign, the outgoing normal is $-a+sN$.

Differentiate $s$ at the two contacts as in \eqref{eq:depth} or
\eqref{eq:ambder}. Contact motions drop out by normality. The two
derivatives are $(a+sw)\cdot Au-(c/t)a\cdot u$ and
$-(a+sw)\cdot Au+(c'/t')a\cdot u$, where $c=c'=1$ in Euclidean space
and $c,c'$ are the coefficients of $X$ in \eqref{eq:ambdepth} otherwise.
Hence, using the positive metric on $E$,
\begin{equation}\label{eq:two}
 \begin{split}
 A(a+sw)&=\lambda a,\qquad \lambda=\tfrac12(c/t+c'/t'),\\
 |a|^2+s^2&=\lambda\, a\cdot A^{-1}a.
 \end{split}
\end{equation}
The mirror is already a convex quadric, so $A>0$ and the second identity
forces $\lambda>0$ even on the sphere. Differentiating it in $a$ and
using the first identity and \eqref{eq:slope} gives $\dd_a\lambda=0$.
Thus on a matching patch $\lambda$ depends only on the mirror point.

\subsection{Constancy of the pencil parameter}
In Euclidean space write the outer equation $x^TBx=1$. Then on $E$
\[
          A^{-1}=|Bx|(B^{-1}-xx^T)|_E.
\]
Indeed the matrix kills $N$ and multiplication by the tangential
projection of $B/|Bx|$ gives identity. From \eqref{eq:two} we obtain
\begin{equation}\label{eq:dualratio}
             \frac{p^TB^{-1}p-H(p)^2}{|p|^2}
                  =\frac{1}{\lambda(x)|Bx|}.
\end{equation}
In a space form write the outer equation $\ang X{CX}=0$, negative
inside, and put $b=\sqrt{\ang{CX}{CX}}$. Then $N=CX/b$ and
$A$ is the tangential projection of $C/b$ on $E$. For $a\in E$,
$C^{-1}a$ is orthogonal to $N$. Removing its $X$ component changes
its image under $C$ only by a normal. Hence
$\ang a{A^{-1}a}=b\ang a{C^{-1}a}$. Since $C^{-1}N=X/b$, the curved
counterpart of \eqref{eq:dualratio} is
\begin{equation}\label{eq:curveratio}
                 \frac{\ang p{C^{-1}p}}{\ang p p}
                    =\frac{1}{\lambda(X)b}.
\end{equation}

In both formulas the left side depends only on the incoming contact,
the right side only on the hit. Keeping $p$ fixed, move the hit in the
section by that tangent plane. All velocities in $E$ orthogonal to $a$
occur, since $a\ne0$. For an open cone of $a$ the constraints force
the differential of the right side to vanish, as $\dim E\ge2$.
Consequently the left side is locally constant at the contacts in a
matching patch. On any elliptic component of the immersion the projection
of the dense open matching incidences onto the contacts is open and
dense since all directions there are nonasymptotic and the bundle projection
is open. The left side is $C^1$ on the component, so its differential
vanishes everywhere. Denote the constant by $\tau>0$.

In Euclidean space $H(p)^2=p^TFp$ on open normal cones, with
$F=B^{-1}-\tau I$. Differentiation yields $H(p)y=Fp$. If $F$ were
singular an open patch with $H\ne0$ would lie in a proper linear
subspace, contrary to curvature. Nor can $H$ vanish identically there,
since $\dd H=y\cdot\dd p$. Thus $F$ is invertible, $H$ never vanishes,
and $y^TF^{-1}y=1$.

In a space form put $D_0=C^{-1}-\tau I$. The ambient cone of incoming
normals satisfies $\ang p{D_0p}=0$. Differentiating and using its
tangent equation $\ang{\dd p}Y=0$ gives $D_0p$ proportional to $Y$.
It cannot vanish on an open patch since those normals span the ambient
space, for a fixed vector orthogonal to them all would annihilate all
their derivatives and hence be proportional to every $Y$ there. Also
$D_0\ne0$ since $C$ is not scalar. Thus the image of $D_0$ contains
the span of an open elliptic patch, and $D_0$ is invertible. We obtain
$\ang Y{D_0^{-1}Y}=0$, confocal as in \eqref{eq:ambientpencil} with
$D=D_0$, $\alpha=-\tau$. The sign is the separating sign since
$\ang N{D_0N}=-\tau$ at the outer mirror.

In either setting the nonsingular second form of the resulting quadric
persists at limits. Each elliptic component is therefore closed in the
immersion manifold. Every source component is compact, hence has an
elliptic point by a containing chart ball. Its elliptic component is
therefore the entire source component. Its image is open by local
embedding and closed by compactness in a quadric
component, hence a whole compact ellipsoid in the chart. This proves the
claimed image statement. In fact the restriction to each component is a proper
local diffeomorphism onto an ellipsoid boundary, hence a covering.
Since $d-1\ge2$ the target is simply connected and each such covering
from a connected component has one sheet. Different components can
still have the same image.
Conversely the boundary of each full-dimensional confocal interior body
has invariant tangent lines by the symmetry of the perspective set.

\section*{Scope of the verification}

The classifications are proved above independently of computation. A partial Lean~4 formalization proves
the real cubic recurrence, word separation, a lower bound on the line
count and Zariski density at fixed real inputs, also after scalar extension. It proves
the finite-sheet product argument. Its matrix rank bound assumes
independence, the bracket bound, wordwise simultaneous vanishing and
implicit differentiation with nonzero height derivatives. The latter
need not hold for initial equations with multiple roots.
The passage from mirrors to the cubic, continuation, moving germs and
the construction of independent initials are outside this formalization.

For Euclidean confocal quadrics the formalization proves flight and
reflection identities, commutation and generic independence modulo
speed. For independence it uses regular resolvent values and block
sums in place of the residue selection. For a \emph{prescribed} ellipsoidal or focal solid
it proves the support criterion and constancy of the parameter along
differentiable paths with continuous normals. For the quartic it checks
the gradient, positive Hessian, horizontal prefix integrals and
an independence witness with an auxiliary row, and vanishing of the homogenized equation and
its first derivatives at isotropic infinity. Irreducibility and the
upper bounds are proved here. None of the five classifications is
formalized in full. In particular shell necessity, the $C^2$ argument,
reconstruction of the inner body, immersed tangencies and the
space-form results are outside the formalization.

The accompanying Python checks are illustrative. They test selected
identities for the pencils, quartic and recurrence by exact arithmetic,
and finite rank examples modulo $65537$. Two interval calculations
separate $4096$ ratios and $2048$ lines at depth $12$ for
$r=1/2$, $b=c=1$. The shell trajectory and the linearization
\eqref{eq:waist} are floating-point comparisons. No classification
or density claim relies on these computations.

\section*{Author contributions and use of AI}
Peiwei Wu and Qian Peng conceived the research program, shaped the mathematical framework and proof strategy, and take responsibility for the content of the paper. AI assistants (Antigravity and Codex) contributed to proof exploration, verification scripting, Lean 4 formalization, and manuscript drafting.

\end{document}